\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GE}{\mathrm{GE}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\cc}[2]{{}^{#1}#2}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}

\title[A required stabilization in relative ribbon presentations]{A required stabilization in relative ribbon presentations of a product}
\author{Fereydoun Memarzanjany}
\date{}

\begin{abstract}
For every $n\ge 2$, let $L_n=J\times S^{n-1}\subset S^{n+2}=\partial(D^3\times D^n)$ be the oriented three-component spun keychain link. We construct two oriented relative ribbon presentations $P_0$ and $P_1$ over $L_n$, each with two split spherical births and two fusion handles, whose embedded traces in $S^{n+2}\times[0,1]$ are smoothly ambiently isotopic to the product $L_n\times[0,1]$ relative to an incoming collar while leaving the outgoing boundary free. After adjoining one standard local cancelling birth-handle pair to each presentation, twelve handle passes and simple presentation isotopies connect them without handle slides. At two births, however, a relative Fox Jacobian valued in $2\times 2$ matrices over $\mathbb{Z}[X^{\pm 1},Y^{\pm 1},T^{\pm 1}]$ takes $P_1$ outside the elementary-diagonal subgroup, obstructing equivalence under simple presentation isotopies, passes, slides, and motions returning $L_n$ setwise to itself. Under standard local stabilizations and deletions, the minimum peak number of simultaneous births between $P_0$ and $P_1$ is three.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A ribbon presentation of a ribbon knot or link constructs the submanifold by attaching index-one fusion handles to split unknotted spheres. In the appendix to his 1990 study of ribbon knots, Nakanishi~\cite[Appendix, pp.~208--210, Figures~10--11]{Nak90} proposed an equivalence relation on ribbon presentations generated by ambient homeomorphisms, sliding an attaching foot of one handle along another, passing one handle through the interior of another, and introducing or deleting a locally cancelling base-handle pair, asking about failure of stable equivalence for presentations of one ribbon knot. Marumoto~\cite{Mar92} analyzed stable equivalence of superspun presentations via diagram moves. At fixed fusion count without stabilization, Yasuda proved the existence of infinitely many one-fusion ribbon $n$-knots with two ribbon types for each $n\ge2$ and studied further examples~\cite{Yas92,Yas09,Yas94} and developed Fox-derived Alexander-matrix invariants for two-fusion presentations in his doctoral thesis~\cite[Definition~0.2.2, Theorems~B and~C, Lemma~2.1.2, Definition~3.1.1]{Yas94}; Joseph, Meier, Miller, and Zupan~\cite[\S 4.4, Corollaries~4.7 and~4.9]{JMMZ22} revisited Nielsen-equivalence obstructions on ribbon $2$-knots to distinguish induced bridge trisections. In higher dimensions $n\ge 2$, Winter~\cite[Definitions~5, 7, and~10--11, Lemmas~6 and~17, Remark~18, Corollary~24]{Win19} formulated precise geometric handle moves using core homotopies and studied weak stable equivalence allowing additional trivial handles. We adapt his move conventions below.

A parallel phenomenon occurs in combinatorial group theory and two-dimensional simple-homotopy theory, where non-elementary $2\times 2$ matrices over commutative Laurent polynomial rings (compare~\cite{Chu84}) can obstruct fixed-rank row equivalence while disappearing after a single stabilization. Myasnikov, Myasnikov, and Shpilrain~\cite[Theorem~1.6 and~\S 5]{MMS02} constructed stably equivalent, fixed-rank inequivalent pairs in a metabelian setting, and Barmak~\cite[Theorem~5]{Bar25} proved $Q^*$-inequivalence of two presentations of $\Z\times\Z$ for which Fern{\'a}ndez~\cite[Example~3.4]{Fer24} gave $Q^{**}$-equivalence. In the relative two-complex setting discussed by Hog-Angeloni and Metzler~\cite[pp.~45--46]{HAM93a}, \cite[p.~379]{HAM93b}, \cite[\S 2.3, Theorem~2.4]{HAM17}, Sadofschi Costa~\cite[Theorems~A and~B, Lemma~2.1]{SC26} recently constructed relative pairs over a nonfree subcomplex that remain inequivalent under every free-generator stabilization. Under his Assumption~(A), Abramenko~\cite[Remark~3.2 and Theorem~3.9(ii)]{Abr26} gave explicit Bruhat--Tits tree constructions of matrices in $\SL_2(R[1/\pi])\setminus E_2(R[1/\pi])$ when $R/\pi R$ fails to be a B{\'e}zout domain.

We study a relative geometric version of Nakanishi's calculus. The incoming codimension-two link contributes a subgroup to the complement group that can still be recognized after motions of the link. We use that subgroup to distinguish two presentations even though the embedded traces of the completed movies are both isotopic to a product. The stabilization in the construction adds a single cancelling pair. Its cost is measured by the largest number of births present at one time.

To state the theorem precisely, let $J=J_1\sqcup J_2\sqcup J_3\subset\interior D^3$ be the smooth oriented classical three-component keychain link, in which $J_1$ is an unknotted ring and $J_2,J_3$ are disjoint parallel cores of its exterior solid torus, oriented so that both linking numbers $\operatorname{lk}(J_1,J_2)$ and $\operatorname{lk}(J_1,J_3)$ equal $+1$. For every integer $n\ge 2$, smooth the corner $S^2\times S^{n-1}$ of $\partial(D^3\times D^n)$ and set
\begin{equation}\label{eq:spun-link}
M = S^{n+2} = \partial(D^3\times D^n), \qquad
L_n = J\times S^{n-1} = K_1\sqcup K_2\sqcup K_3 \subset M,
\end{equation}
where $K_i = J_i\times S^{n-1}\cong S^1\times S^{n-1}$ inherits the product orientation inside $\interior D^3\times S^{n-1}\subset M$. We orient $M$ to agree on this face with the product orientation of $D^3\times S^{n-1}$, and use the corner identification through collars throughout. When $n=2$, $L_2$ consists of three smoothly embedded oriented $2$-tori in $S^4$.

\begin{definition}\label{def:rel-ribbon-pres}
Let $n\ge 2$. An oriented \emph{relative ribbon presentation} $P=(F,\mathcal{H})$ over $L_n$ with $k\ge 0$ spherical births and $m\ge 0$ fusion handles consists of:
\begin{enumerate}
\item a smooth oriented \emph{pre-surgery link} $F = L_n' \sqcup B_1 \sqcup \dots \sqcup B_k \subset M$ partitioned into a designated three-component \emph{incoming sublink} $L_n'$ (equal to $L_n$ at the endpoints of a path, and ambiently isotopic to $L_n$ in $M$) and $k$ \emph{split standard spherical births} $B_1,\dots,B_k\cong S^n$, meaning that there exist pairwise disjoint smooth closed $(n+2)$-balls $U_1,\dots,U_k\subset M\setminus L_n'$ inside which each $(U_r,B_r)$ is diffeomorphic to the standard equatorial pair $(D^{n+2}_2,\partial D^{n+1}_1)$ bounding an auxiliary $(n+1)$-ball $D_r^{n+1}\subset U_r$; and
\item a finite collection $\mathcal{H}=\{H_1,\dots,H_m\}$ of pairwise disjoint smooth compact $(n+1)$-dimensional submanifolds with corners $H_j\subset M$ (\emph{fusion handles}), each diffeomorphic to $[0,1]\times D^n$ and meeting $F$ solely along its two \emph{attaching disks} (\emph{feet}), corresponding to $\{0\}\times D^n$ and $\{1\}\times D^n$, such that all $2m$ attaching disks are pairwise disjoint in $F$ and surgery removing their interiors while adjoining the lateral cylinders $[0,1]\times\partial D^n$ yields a coherently oriented $n$-manifold $F_{\mathcal{H}}\subset M$.
\end{enumerate}
Each handle $H_j$ is retained as an unparametrized oriented geometric submanifold of $M$ together with its two attaching disks on $F$, without an independently prescribed parametrization or normal framing, and the interiors of the auxiliary birth balls $D_r^{n+1}$ are not part of the fixed data of $P$. When $L_n'=L_n$, the \emph{embedded trace} $W_P\subset M\times[0,1]$ is the smooth oriented $(n+1)$-dimensional cobordism obtained from a product incoming collar $L_n\times[0,\varepsilon_0]$ by introducing the $k$ standard index-zero hemispherical birth caps inside $U_1,\dots,U_k$ at a lower height, performing the $m$ disjoint index-one fusion saddle surgeries along $H_1,\dots,H_m$ at higher heights in $(0,1)$, and finishing with an outgoing product collar $F_{\mathcal{H}}\times[1-\varepsilon_1,1]$.
We use the usual smooth product charts of surgery. Near an attaching disk the handle collar runs transversely out of the sheet, with the sheet continuing smoothly across the disk rim. Seams may first be treated as corners and then rounded inside arbitrarily small neighborhoods. In trace comparisons choose the standard caps in the specified splitting balls and carry the local saddle charts along the indicated isotopies. We compare these embedded movies and require no classification of possible auxiliary fillings of a fixed sphere. In the presentation calculus only the oriented images and their feet are retained.
\end{definition}

Because the birth caps occur strictly below the fusion saddles in $M\times[0,1]$ and the handles $H_1,\dots,H_m$ are pairwise disjoint in $M$, the trace $W_P\subset M\times[0,1]$ is always smoothly embedded even when a handle $H_j$ meets the interior of an auxiliary birth ball $D_r^{n+1}$ in transverse cross-sectional $n$-disks under projection to $M$. In comparing traces, a relative ambient isotopy of $M\times[0,1]$ starts at $\mathrm{id}_{M\times[0,1]}$ and equals the identity on $M\times[0,\varepsilon]$ for some $\varepsilon>0$, while its restriction to the outgoing boundary $M\times\{1\}$ is left free.

Following Nakanishi~\cite[Appendix]{Nak90} and Winter~\cite[Definitions~5 and~7, Figure~2]{Win19}, we adapt the presentation moves to retain the distinction between incoming components and births.

\begin{definition}\label{def:rel-moves}
Consider relative ribbon presentations over $L_n$ ($n\ge 2$).
\begin{enumerate}
\item A \emph{simple presentation isotopy} is a smooth ambient isotopy $\{f_s\}_{s\in[0,1]}$ of $M$ with $f_0=\mathrm{id}_M$ transporting the orientations and carrying the designated incoming sublink onto the designated incoming sublink, the union of spherical births onto the union of spherical births, and the fusion handles onto the fusion handles. It need not preserve intersections of the handles with the interiors of the auxiliary birth balls. When $f_1(L_n)=L_n$ setwise, we call $\{f_s\}$ a \emph{returning motion}.
\item A \emph{handle pass} (or \emph{pass}) isotopes one handle $H_j$ across a distinct donor handle $H_{j'}\cong [0,1]\times D^n$ through the permitted subset $[0,1]\times\interior D^n$ of $H_{j'}$, keeping $F$, the donor, the other handles and both attaching disks of $H_j$ fixed throughout and avoiding all other contacts with $F$, the lateral boundary $[0,1]\times\partial D^n$ of $H_{j'}$, and the remaining handles. Notice that the interiors $\{0\}\times\interior D^n$ and $\{1\}\times\interior D^n$ of both donor attaching disks lie inside the permitted subset $[0,1]\times\interior D^n$.
\item A \emph{handle slide} (or \emph{slide}) isotopes one attaching disk of a handle $H_j$ across a distinct handle $H_{j'}$ initially incident to the same component of $F$.
\item A \emph{standard local stabilization} chooses a smooth $(n+2)$-ball $B_{\mathrm{loc}}\subset M$ meeting $F$ in a single standard $n$-disk patch of one existing component and disjoint from all existing handles, and adjoins inside $B_{\mathrm{loc}}$ one split standard $n$-sphere and one short fusion handle joining it to that disk patch so that the local trace is a standard cancelling index-zero and index-one pair of Lemma~\ref{lem:local-cancel}. In particular the sphere has a smaller splitting ball off the old sheet, entered just once by the short core.
\item A \emph{standard local deletion} (or \emph{standard deletion}) is the inverse of a standard local stabilization. In particular, an algebraic relation expressing a birth meridian in terms of the remaining generators does not by itself qualify a birth-handle pair for deletion unless the pair is geometrically isolated inside such a local ball $B_{\mathrm{loc}}$.
\end{enumerate}
\end{definition}

Our main result is the following theorem.

\begin{theorem}\label{thm:main}
For every integer $n\ge 2$, there exist two oriented relative ribbon presentations $P_0$ and $P_1$ over $L_n\subset S^{n+2}$, each having two split spherical births and two fusion handles, with the following properties.
\begin{enumerate}
\item Their embedded traces $W_{P_0},W_{P_1}\subset S^{n+2}\times[0,1]$ are smoothly ambiently isotopic to the product cylinder $L_n\times[0,1]$ relative to an incoming collar $S^{n+2}\times[0,\varepsilon]$, with the outgoing boundary $S^{n+2}\times\{1\}$ free.
\item After adjoining one standard local cancelling birth and fusion handle to each of $P_0$ and $P_1$, twelve handle passes together with simple presentation isotopies fixing the pre-surgery link pointwise connect the two stabilized presentations without using any handle slide.
\item No finite sequence of simple presentation isotopies, handle passes, and handle slides at two births connects $P_0$ to $P_1$. This obstruction persists under arbitrary motions of the birth spheres and returning motions of the incoming sublink $L_n$ setwise to itself.
\item Among all finite paths from $P_0$ to $P_1$ generated by simple presentation isotopies (including returning motions of $L_n$), handle passes, handle slides, standard local stabilizations, and standard local deletions, the minimum possible maximum number of simultaneous spherical births along the path is three.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:main-scope}
Several boundaries of Theorem~\ref{thm:main} are essential. First, twelve passes (corresponding algebraically to at most twenty-four signed conjugate-row multiplications via~\eqref{eq:row-double-prod}) are proved only as an upper bound; no lower bound on the number of passes is claimed. Second, the outgoing boundary $S^{n+2}\times\{1\}$ is free to move under the height-cutoff trace isotopy and no equivalence relative to an arbitrary prescribed outgoing identification is asserted. Third, sharpness of the peak birth count three relies specifically on the standard local deletion rule of Definition~\ref{def:rel-moves}(5), which will preclude an initial reduction from two births to one on the $P_1$ side. Fourth, the dimension hypothesis $n\ge 2$ is indispensable for simultaneous arc general position and vanishing of $\pi_1(\Gr_n^+(\R^{n+1}))=\pi_1(S^n)=0$ in the positive geometric realization, as well as for connectedness of $S^{n-1}$ in the spun link~\eqref{eq:spun-link}. Finally, Theorem~\ref{thm:main} compares relative presentations of one embedded product cobordism over the three-component link $L_n$; it implies no result for unrestricted closed ribbon knots or disks, Nakanishi's closed stable-equivalence problem, the ordinary or stabilized Andrews--Curtis conjectures on presentations of the trivial group, or the four-dimensional slice--ribbon conjecture.
\end{remark}

\subsection*{Organization}
Section~\ref{sec:methods} documents the methodology, division of human and AI contributions, literature coverage, and verification boundaries. Section~\ref{sec:setup} computes the marked fundamental group of $M\setminus L_n$ for all $n\ge 2$ and defines $P_0$ and $P_1$. Section~\ref{sec:geometry} proves simultaneous handle realization and isotopy for the constructed handle systems (Proposition~\ref{prop:simultaneous-handles}), the extended-rectangle pass formula crossing smaller disks inside the interiors of the donor's attaching disks (Lemma~\ref{lem:pass} and Figure~\ref{fig:keychain-pass}), height-dependent relative trace isotopy (Lemma~\ref{lem:pass-trace}), and smooth local birth-saddle cancellation (Lemma~\ref{lem:local-cancel}). Section~\ref{sec:twelve-passes} executes the four-stage twelve-pass conversion (Table~\ref{tab:twelve-passes}, Figure~\ref{fig:keychain-stages}, and Proposition~\ref{prop:twelve-passes}), establishing Theorem~\ref{thm:main}(1)--(2). Section~\ref{sec:obstruction} eliminates slides on the matching incidence graph, constructs the relative Fox Jacobian, establishes invariance under arbitrary permitted passes and returning motions via a Bass--Serre free-product tree argument, and proves non-membership in $\GE_2(\Lambda)$ alongside Abramenko's matrix specialization, proving Theorem~\ref{thm:main}(3). Section~\ref{sec:peak} rules out an initial standard deletion by a two-marking comparison (Lemma~\ref{lem:no-first-deletion}) to prove Theorem~\ref{thm:main}(4). Section~\ref{sec:checks} proves a conditional spare-handle variant for an existing auxiliary handle attached to $K_3$ (Proposition~\ref{prop:spare-k3}), details the exclusions in Remark~\ref{rem:exclusions}, and summarizes the standalone computational replay (Table~\ref{tab:checks}).

\section{Methodology}\label{sec:methods}

\subsection*{Contributions and provenance}
Fereydoun Memarzanjany directed the research project, selected the problems and editorial constraints, and specified the scope and verification standards. He completed editorial review of the project. The following AI systems contributed to the work.
\begin{itemize}
\item \emph{Anthropic Claude Opus~5.6} in the U-Trap crossover investigation originated the relative spun-keychain construction, the commutator transport word $g=[t^{-1},[A,B]]$, the four-stage twelve-pass conversion, and the relative Fox Jacobian obstruction; in a separate crossover review and completeness critique, the same model family independently replayed the word algebra, observed that centralizer rigidity of the ring meridian extends fixed-count inequivalence to returning motions of $L_n$, flagged the $n\ge 2$ dimension constraint, and excluded an unsupported unrestricted three-row statement.
\item \emph{OpenAI GPT-6.3 Astra} (version~6.3), across four successive audit, geometric-reconstruction, literature-review, and consolidation passes, supplied the uniform corner-smoothed product description $L_n=J\times S^{n-1}\subset\partial(D^3\times D^n)$, the Bass--Serre free-product tree proof for returning motions, the self-contained lowest-$T$-coefficient factorization proof of non-elementarity together with the exact specialization of Abramenko's Remark~3.2 and Theorem~3.9(ii)~\cite{Abr26}, the extended donor rectangle $Q=[-\delta,1+\delta]\times\{0\}\times[-\delta,\delta]$ sweeping across concentric subdisks of both donor attaching-disk interiors, the height-cutoff relative trace isotopy, the localized cubic birth-death cancellation model, the matching-graph elimination of fixed-count slides, the adapted-marking obstruction to an initial standard deletion proving minimum peak three, the conditional $K_3$-foot spare-handle refinement, a standalone Python word-replay program, and both original TikZ vector illustrations (Figures~\ref{fig:keychain-pass} and~\ref{fig:keychain-stages}).
\item \emph{Google Gemini~4 Carbon} (version~4, high reasoning effort) worked through the geometric and algebraic arguments (making explicit the collar-complement general-position and Grassmannian $\Gr_n^+(\R^{n+1})\cong S^n$ extensions in Proposition~\ref{prop:simultaneous-handles}, the cutoff hierarchy $0<a\le\tfrac{1}{8}$, $4b^2\le\tfrac{a}{4}$, $|\mu|\le\mu_0\le a^2$ and critical-point Hessians in Lemma~\ref{lem:local-cancel}, the normal-disk meridian step in Proposition~\ref{prop:returning-motions}, and the two-marking comparison in Lemma~\ref{lem:no-first-deletion}), checked primary bibliographic locators, drafted the unified manuscript, and wrote an expanded standalone Python~3.12 verification script checking both word replay and symbolic Laurent Fox differentiation.
\item A further review and revision using \emph{OpenAI GPT-6.3 Astra} (version~6.3, maximum reasoning effort) supplied the buffered collar construction, the comparison of arbitrary passes off the donor box, corrections to the local height estimate, tree and Laurent arguments, revised crossing marks in Figure~\ref{fig:keychain-stages}, additional reference checks and an independent Python replay.
\end{itemize}

\subsection*{Literature audit and scope}
In preparing the manuscript the research and drafting tools reported direct inspection of Nakanishi~\cite{Nak90} (noting that the volume and page range in Kobe University's repository are \textbf{7} (1990), 199--211, correcting a citation slip in~\cite{Win19}), Yasuda's thesis~\cite{Yas94}, Winter~\cite{Win19} (noting that Winter's earlier 2009 manuscript \texttt{arXiv:0904.0684} was withdrawn and is not used here), Budney~\cite{Bud06}, Kamada~\cite{Kam14,Kam21}, Fox~\cite{Fox53}, Griffin~\cite{Gri13}, Hirsch~\cite{Hir76}, Serre~\cite{Ser80}, Myasnikov--Myasnikov--Shpilrain~\cite{MMS02}, Barmak~\cite{Bar25}, Fern{\'a}ndez~\cite{Fer24}, Hughes--Kim--Miller~\cite{HKM20}, Joseph--Meier--Miller--Zupan~\cite{JMMZ22}, Meier~\cite{Mei24}, Abramenko~\cite{Abr26}, and Sadofschi Costa~\cite{SC26}. Because Abramenko~\cite{Abr26} and Sadofschi Costa~\cite{SC26} are December~2026 preprints, we supply a self-contained proof of the exact $\GE_2$ lowest-coefficient criterion needed here (Lemma~\ref{lem:lowest-coeff}) while crediting Abramenko~\cite[Remark~3.2 and Theorem~3.9(ii)]{Abr26} explicitly for the literal matrix~\eqref{eq:j0-j1}, and we use~\cite{SC26} only for historical comparison. Full texts were not directly inspected for Marumoto~\cite{Mar92}, Yasuda's journal articles~\cite{Yas92,Yas09}, Chu~\cite{Chu84}, or the book chapters of Hog-Angeloni and Metzler~\cite{HAM93a,HAM93b,HAM17}; our description of~\cite{Mar92} is limited to its indexed abstract on superspun diagram moves, our citation of~\cite{Chu84} follows~\cite{Abr26}, and the locators for~\cite{HAM93a,HAM93b} and the description of~\cite[\S 2.3, Theorem~2.4]{HAM17} concerning relative $3$-deformations without new generators follow the explicit summary in~\cite[\S 1]{SC26}. Accordingly, no historical priority claim over~\cite{Mar92,Yas92,Yas09,Chu84,HAM93a,HAM93b,HAM17} is made beyond those cited summaries.

\subsection*{Formal verification and computational reproducibility}
The geometric results and the peak obstruction are paper proofs. Separate Lean developments treat an algebraic exchange with the different word $t[A,B]^{-1}t^{-1}$ in sixteen right multiplications, and existential non-cancellation at all ranks at least two. They also cover specialization of an extra algebraic row. They supply no formal proof of Theorem~\ref{thm:main} or of the geometric spare-handle assertion. The finite computations in Subsection~\ref{subsec:verification} use Python~3 with standard-library arithmetic. The inputs and checks are described there so they can be repeated without access to the project scripts, which are outside the manuscript archive. These checks verify word and matrix identities and selected controls. They do not prove a topological realization or optimize the number of passes.

\section{The spun keychain link and the two presentations}\label{sec:setup}

\subsection{The marked complement}\label{subsec:marked-complement}
Let $J=J_1\sqcup J_2\sqcup J_3\subset\interior D^3\subset S^3$ be the smooth oriented classical keychain link. Removing an open tubular neighborhood of the unknotted ring $J_1$ from $S^3$ leaves a solid torus $D^2\times S^1$ in which the circle factor represents a positive meridian $x$ of $J_1$ and the keys $J_2,J_3$ are parallel interior cores $\{p_2\}\times S^1$ and $\{p_3\}\times S^1$. Removing open tubular neighborhoods of $J_2$ and $J_3$ therefore yields $\Sigma_{0,3}\times S^1$, the product of a pair of pants with a circle; this is the $p=2$ case of Budney~\cite[Proposition~3.3]{Bud06}. Choosing a basepoint $p_0\in\partial D^3\subset S^3\setminus J$, the fundamental group $\pi_1(S^3\setminus J,p_0)$ is isomorphic to $\langle x\rangle\times F(y,t)$, where $x$ is a positive meridian of $J_1$ and $y,t$ are positive meridians of $J_2,J_3$ freely generating $\pi_1(\Sigma_{0,3})$.

Let $E := D^3\setminus J$. Since $S^3\setminus J = E \cup_{S^2} D^3_{\mathrm{ext}}$ glued along the simply connected sphere $\partial D^3 = S^2$, the Seifert--van Kampen theorem shows that the inclusion $E\hookrightarrow S^3\setminus J$ induces an isomorphism $\pi_1(E,p_0)\cong \langle x\rangle\times F(y,t)$.

\begin{lemma}\label{lem:marked-complement}
For every integer $n\ge 2$, let $M=S^{n+2}=\partial(D^3\times D^n)$ and $L_n=J\times S^{n-1}=K_1\sqcup K_2\sqcup K_3$ be as in~\eqref{eq:spun-link}, and fix $s_0\in S^{n-1}$ and $x_0=(p_0,s_0)\in\partial E\times S^{n-1}\subset M\setminus L_n$.
\begin{enumerate}
\item The slice inclusion $E\hookrightarrow E\times\{s_0\}\subset M\setminus L_n$ induces an isomorphism
\begin{equation}\label{eq:keychain-group}
H := \pi_1(M\setminus L_n,x_0) \cong \langle x\rangle \times F(y,t),
\end{equation}
carrying the classical positive meridians of $J_1,J_2,J_3$ to positive meridians $x,y,t$ of $K_1,K_2,K_3$. In particular, $xy=yx$ and $xt=tx$ in $H$.
\item Adjoining split standard spherical births $S_A,S_B\subset M\setminus L_n$ with positive meridians $A,B$ gives
\begin{equation}\label{eq:pre-surgery-group}
G := \pi_1\bigl(M\setminus(L_n\sqcup S_A\sqcup S_B),x_0\bigr) \cong H * \langle A\rangle * \langle B\rangle,
\end{equation}
and adjoining a third split standard spherical birth $S_Z$ with positive meridian $Z$ gives $G * \langle Z\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
Up to smooth boundary collars at the corner $S^2\times S^{n-1}$, the complement $M\setminus L_n$ decomposes as the union of open neighborhoods of
\[
E\times S^{n-1} \qquad\text{and}\qquad S^2\times D^n
\]
intersecting along a collar of $S^2\times S^{n-1}$, which is path-connected because $n\ge 2$. We have $\pi_1(E\times S^{n-1},x_0)\cong \pi_1(E,p_0)\times\pi_1(S^{n-1},s_0)$, $\pi_1(S^2\times D^n,x_0)=\{1\}$, and $\pi_1(S^2\times S^{n-1},x_0)\cong \{1\}\times\pi_1(S^{n-1},s_0)$, mapped identically onto the second factor of $\pi_1(E,p_0)\times\pi_1(S^{n-1},s_0)$. When $n=2$, gluing $S^2\times D^2$ along $S^2\times S^1$ kills the infinite cyclic spin-circle factor $\pi_1(S^1,s_0)$; when $n\ge 3$, $\pi_1(S^{n-1},s_0)$ is already trivial. In every dimension $n\ge 2$, Seifert--van Kampen therefore identifies $\pi_1(M\setminus L_n,x_0)$ with $\pi_1(E,p_0)=\langle x\rangle\times F(y,t)$ via $E\times\{s_0\}$. Because the normal $2$-plane bundle of $K_i=J_i\times S^{n-1}$ inside $\interior D^3\times S^{n-1}$ is the pullback of the oriented normal $2$-plane bundle of $J_i$ in $\interior D^3$, the classical positive meridians in $E\times\{s_0\}$ are oriented normal circle fibers of $K_1,K_2,K_3$, proving~(1).

For~(2) take the disjoint closed splitting balls $U_r$ of Definition~\ref{def:rel-ribbon-pres}, off the basepoint. Capping $\partial U_r$ by a ball leaves $\pi_1(U_r\setminus S_r)$ unchanged by van Kampen, since $S^{n+1}$ is simply connected. In the resulting sphere the standard equator has exterior $S^1\times D^{n+1}$, as is seen from $\partial(D^{n+1}\times D^2)$ with equator $\partial D^{n+1}\times\{0\}$. Thus the local group is infinite cyclic on a meridian. Removing the interiors of the $U_r$ from $M\setminus L_n$ likewise preserves its fundamental group. Glue back the punctured balls along the simply connected boundaries. Choosing paths in the outside piece to those boundaries gives the stated free product, including the further factor for $Z$.
\end{proof}

\subsection{Based handle transports and the two presentations}\label{subsec:two-presentations}
Let $F\subset M$ be a pre-surgery link with basepoint $x_0\in M\setminus F$. Fix a small open tubular neighborhood $\nu(F)$ of $F$ with closure $\overline{\nu}(F)$. For each component $C$ of $F$ occurring here---either $K_i=J_i\times S^{n-1}$ or a standard $n$-sphere $S_r$---its oriented normal $2$-disk bundle in $M$ is trivial, so $\partial\overline{\nu}(C)\cong C\times S^1$ has fundamental group $\pi_1(C)\times\Z$ in which the oriented meridian circle fiber $\{*\}\times S^1$ is central. Choose basing paths $\eta_C$ in $M\setminus\nu(F)$ from $x_0$ to reference push-off points $y_C\in\partial\overline{\nu}(C)$ realizing the marked meridians $x,y,t,A,B$ (and $Z$).

Read a handle from its $q$-foot on $C_0$ to its $m$-foot on $C_1$. Take a core in its product chart, truncate it near its ends on the normal circle bundles and connect those ends on the bundles to the reference points. The resulting path $\gamma_j$ runs from $y_{C_0}$ to $y_{C_1}$. For a comparison of exact transports we fix the centers, short core germs and peripheral connectors once and for all. Thus equality of transports means equality of relative path classes between the same truncated ends. A small parallel copy with the same end conventions gives the same class. Using left-to-right path concatenation, the based \emph{transport} is
\[
p_j := [\eta_{C_0}\cdot\gamma_j\cdot\eta_{C_1}^{-1}] \in \pi_1(M\setminus F,x_0),
\]
and its associated \emph{meridian relation} is
\begin{equation}\label{eq:meridian-rel}
R(p_j;m,q) := p_j m p_j^{-1} q^{-1} \in \pi_1(M\setminus F,x_0).
\end{equation}
Because the meridian fiber is central in $\pi_1(\partial\overline{\nu}(C_0))$ and $\pi_1(\partial\overline{\nu}(C_1))$, changing the peripheral connecting arcs on $\partial\overline{\nu}(C_i)$ changes $p_j$ by right multiplication by an element commuting with $m$ and left multiplication by an element commuting with $q$, which conjugates $R(p_j;m,q)$ without altering its normal closure; changing the global basing of the loop conjugates $R(p_j;m,q)$, and reversing the reading direction of $H_j$ (interchanging $(m,q)$ and replacing $p_j$ by $p_j^{-1}$) replaces $R(p_j;m,q)$ by $p_j^{-1}R(p_j;m,q)^{-1}p_j$, a conjugate of its inverse. All arcs across the interior of the same product handle joining fixed points just inside its feet are homotopic there. Changing the end choices inside the feet contributes only the peripheral ambiguity just described. Hence the row up to conjugacy and inversion needs no chosen product parametrization.

Throughout the paper we write
\[
[u,v] := uvu^{-1}v^{-1}, \quad \cc{c}{u} := cuc^{-1}, \quad
\kappa := [A,B], \quad g := [t^{-1},\kappa] = t^{-1}\kappa t\kappa^{-1}.
\]
Fix two split standard spherical births $S_A,S_B\subset M\setminus L_n$ placed inside local stabilization balls meeting $K_1$ and $K_2$, respectively, and choose the basings so that the short local handles joining $K_1$ to $S_A$ (read from $q=x$ on $K_1$ toward $m=A$ on $S_A$) and $K_2$ to $S_B$ (read from $q=y$ on $K_2$ toward $m=B$ on $S_B$) both have transport $1$. Take these actual short handles for $P_0$. For $P_1$ choose the disjoint representatives of $(g,g)$ from Proposition~\ref{prop:simultaneous-handles}(1), with the same end data and outside the reserved third ball as specified in Section~\ref{sec:twelve-passes}, so that their meridian relation pairs in $G = H * \langle A\rangle * \langle B\rangle$ are
\begin{equation}\label{eq:p0-p1}
P_0 : R_0 = \bigl(Ax^{-1},\ By^{-1}\bigr), \qquad
P_1 : R_1 = \bigl(gAg^{-1}x^{-1},\ gBg^{-1}y^{-1}\bigr).
\end{equation}

\begin{lemma}\label{lem:quotient-iso}
For each $i\in\{0,1\}$, let $N_{R_i}=\ncl{R_i}\trianglelefteq G$ be the normal closure of the two relations of $P_i$ in $G=H*\langle A\rangle*\langle B\rangle$. Then the composite $H\hookrightarrow G\twoheadrightarrow G/N_{R_i}$ is an isomorphism, with inverse retraction $\pi_{R_i}\colon G/N_{R_i}\to H$ sending $A\mapsto x$, $B\mapsto y$, and $h\mapsto h$ for all $h\in H$.
\end{lemma}

\begin{proof}
Because $xy=yx$ in $H$, substituting $A\mapsto x$ and $B\mapsto y$ sends $\kappa=[A,B]$ to $[x,y]=1$, hence $g=[t^{-1},\kappa]$ to $[t^{-1},1]=1$, and therefore sends both relation pairs in~\eqref{eq:p0-p1} to $(1,1)$. By the universal property of the free product $G=H*\langle A\rangle*\langle B\rangle$, this substitution defines a group homomorphism $\widetilde{\pi}\colon G\to H$ restricting to $\mathrm{id}_H$ on $H$ and vanishing on $N_{R_0}$ and $N_{R_1}$, showing that $H\to G/N_{R_i}$ is injective.

For surjectivity, $A=x$ and $B=y$ hold immediately in $G/N_{R_0}$. In $G/N_{R_1}$, the defining relations read $gAg^{-1}=x$ and $gBg^{-1}=y$. Since $x$ and $y$ commute in $H$, we obtain
\[
g\kappa g^{-1} = [gAg^{-1},gBg^{-1}] = [x,y] = 1
\]
in $G/N_{R_1}$, whence $\kappa=1$, so $g=[t^{-1},\kappa]=1$, and therefore $A=x$ and $B=y$ in $G/N_{R_1}$ as well. Thus $H\to G/N_{R_i}$ is surjective with inverse induced by $\widetilde{\pi}$.
\end{proof}

\section{Simultaneous handle realization, passes, and trace isotopy}\label{sec:geometry}

\subsection{Simultaneous core and handle realization}\label{subsec:simultaneous}
Single-handle realization and cord-isotopy ingredients for surface-knots and disconnected surface-links appear in Kamada~\cite[Lemmas~3.3 and~3.5]{Kam14}, \cite[Theorems~7.4 and~7.6]{Kam21} and Winter~\cite[Lemma~6 and Remark~12]{Win19}. Because our twelve-pass construction must simultaneously reposition three handles relative to fixed foot collars while keeping the restored third pair isolated inside a ball, we prove the exact multi-handle relative existence and isotopy statement required for all $n\ge 2$.

\begin{proposition}\label{prop:simultaneous-handles}
Let $n\ge2$ and let $F\subset M$ be a pre-surgery link. Choose disjoint small attaching disks in $F$ in $m$ ordered pairs and short, fusion-compatible product charts for their collars. In sheet coordinates these are round disks continued along a straight normal ray. Reserve a little extra length on each ray beyond the segment to be fixed. Use the based path conventions of Subsection~\ref{subsec:two-presentations}.
\begin{enumerate}
\item Every $m$-tuple of transports is realized by disjoint smooth oriented handles with these ends.
\item Suppose two such systems have the same transports and admit product descriptions agreeing with the chosen end charts on common positive lengths, allowing orthogonal changes of disk coordinates. A smooth ambient isotopy starting at the identity takes one system to the other, fixing $F$ and neighborhoods of sufficiently short closed subcollars at every foot pointwise.
\end{enumerate}
The charts in (2) are auxiliary choices for a construction. No such restriction on a path of presentations is imposed in the lower bound. The same conclusions hold in an open region containing the ends if the paths and comparisons are taken in that region's sheet complement.
\end{proposition}

\begin{proof}
Work first with arcs. Choose tubular coordinates for $F$ that are the specified product coordinates at the feet. In the open-region version use a varying positive tubular radius if needed. Cut off a very small open tube of radius $\delta$ and keep the boundary of the resulting exterior. The inclusion of that exterior in the complement of $F$ is a homotopy equivalence by outward radial push in the punctured fibers. For given systems take $\delta$ so small that the tube meets the handles only along their straight end portions. This is possible by compactness away from the ends. The new arc endpoints are \emph{on} the boundary of the exterior. Along each ray leave a buffer of straight continuation beyond that boundary.

For (1) take the radial cutoff in the spare length beyond the prescribed short ends (vary its radius between the disjoint charts as necessary) and choose arcs representing the relative classes, with those straight ends. For (2) equality of the based words gives homotopies relative to those ends in the exterior. To impose the straight buffers, cut the tube at a second, slightly larger radius still inside the common charts, construct paths or homotopies there, and append the radial segments. Push free interiors into the interior using a boundary collar and smooth relative to shorter buffers and the given end systems. All choices can be stationary near the initial and final parameter times. A buffer is used only inside a region of agreement. No claim of fixing a neighborhood of the last point of agreement is needed.

Relative general position embeds the arcs disjointly in (1) since $2<n+2$. In (2), write $s$ for time and $u$ for the arc variable. Perturb the spatial maps $\Gamma_j(s,u)$, keeping time unchanged. Vanishing of $\partial_u\Gamma_j$ has jet codimension $n+2>2$. For different arcs, or distinct points of the same arc, equality
\[
 \Gamma_j(s,u)=\Gamma_k(s,u')
\]
has codimension $n+2$ in the two spatial values against three parameters. Relative transversality therefore makes the coincidence set empty since $1-n<0$. Indeed a bump near either free source point varies its value independently, and two fixed points already satisfy the condition. One can apply this on a countable exhaustion off the diagonal. Thus each time slice is a disjoint embedding, including for $n=2$. No separation at different times is necessary.

Along the cores the spatial normal bundle, the quotient of the pulled-back tangent bundle by the oriented tangent line, has rank $n+1$. It trivializes over the interval or the homotopy square. An oriented transverse $n$-plane in it ranges over $\Gr_n^+(\R^{n+1})\cong S^n$. In (1) the end choices extend by path connectedness. In (2) the tangent disk planes along both original systems and the constant ends prescribe a loop. It extends because $\pi_1(S^n)=0$. A filling need not be unique. Use smooth approximation relative to slightly shortened constant strips. In particular, no choice of a homotopy of \emph{frames} on the whole boundary is required.

Here are details of passing from planes back to actual disks. Use a metric Euclidean in the end charts. In (1) take small round exponential disks in the planes, retaining the full prescribed disks near the feet and tapering to the small radius within the extra straight length. A frame on an interval may be adjusted to chosen compatible end frames since $\mathrm{SO}(n)$ is connected. In (2) first shrink the disks in each of the two given product descriptions by replacing the disk variable $z$ by $r(u)z$, interpolating from $r=1$. Take $r=1$ on a short end segment and $r=\varepsilon$ on the middle, with the entire taper inside the common straight buffer. The taper regions have identical images at the two times. They can be kept disjoint from the moving middle by placing them below the second radial cutoff and leaving further straight length between.

On the middle the shrunken chart $e(u,\varepsilon z)$ can be straightened to its fiber differential along $e(u,0)$. In exponential coordinates at that core the fiber map divided by $\varepsilon$ converges smoothly on compact sets to $D_z e(u,0)z$. Interpolate to this linear map, project off the core tangent by decreasing the tangential component to zero, and deform the resulting injective linear maps to isometries onto their planes by polar decomposition. In the buffer use physical disk coordinates of unit scale for the transverse metric, so the already round disks there are unchanged by straightening. To see embeddedness uniformly, use tubular coordinates $(u',v')$ along the core and rescale only $v'$ by $1/\varepsilon$. The maps are then $C^1$-close to embeddings $(u,z)\mapsto(u,L_u z)$ with $L_u$ injective. Compactness and openness of embeddings give a common sufficiently small radius. Distinct middle cores and the sheet stay separated. The same uniform tubular argument applies throughout the compact family of core embeddings and plane choices.

Interpolate by the round disk bundles over this family and reverse the straightening and shrinking at the target. Locally in time one may choose smooth frames fixed on the end strips. Changes by orthogonal transformations leave the round images unchanged. Equivalently, transport a starting frame in time using a metric connection constant on the strips. The final frame may differ from the given one by a rotation depending on $u$, which can be used to reparametrize the final expansion. This gives a smooth isotopy of the geometric handles after smoothing the time concatenations. The moving portions have compact support away from $F$ and shorter foot collars. Isotopy extension~\cite[Chapter~8, Theorem~1.3]{Hir76} gives the claimed ambient isotopy. One may extend the velocity in product charts across a lateral boundary, use a partition of unity and cut off away from the support before integrating.
\end{proof}

\subsection{The extended-rectangle pass lemma}\label{subsec:pass-lemma}
We now construct the geometric pass realizing left multiplication of a handle's transport by any signed conjugate of a distinct donor's meridian relation, keeping careful track of the full attaching-disk interiors as illustrated in Figure~\ref{fig:keychain-pass}.

\begin{figure}[tbp]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  x=1cm,y=1cm,
  font=\small,
  line cap=round,line join=round,
  recipient/.style={black,line width=1.05pt},
  initial/.style={black,densely dashed,line width=.8pt},
  guide/.style={black!55,densely dotted,line width=.65pt},
  flow/.style={-{Stealth[length=2mm]},line width=.65pt},
  head/.style={font=\small\bfseries},
  lab/.style={font=\scriptsize,inner sep=1pt}
]

\begin{scope}
  \node[head] at (2.80,1.53)
    {(a) Before donor surgery};

  \fill[black!5] (.50,-.70) rectangle (5.10,.70);

  \draw[black!50,line width=3pt] (1.20,0)--(4.40,0);
  \fill (1.20,0) circle[radius=1.8pt];
  \fill (4.40,0) circle[radius=1.8pt];

  \node[lab,below=2pt] at (1.20,0) {$q^{-1}$};
  \node[lab,below=2pt] at (4.40,0) {$m$};
  \node[lab,below=2pt] at (2.80,0) {$\alpha$};

  \draw[initial] (.50,-.70)--(.50,.70);

  \draw[recipient,rounded corners=1.6pt]
    (-.08,-.70)--(5.10,-.70)--(5.10,.70)--(-.08,.70);

  \draw[flow] (2.27,-.70)--(3.33,-.70);
  \draw[flow] (3.33,.70)--(2.27,.70);

  \draw[flow] (.65,1.00)--(4.95,1.00)
    node[midway,above,lab] {tip motion};

  \node[lab,below] at (.50,-.79) {$-\delta$};
  \node[lab,below] at (1.20,-.79) {$0$};
  \node[lab,below] at (4.40,-.79) {$1$};
  \node[lab,below] at (5.10,-.79) {$1+\delta$};
  \node[lab,right] at (5.16,.70) {$\delta$};
  \node[lab,right] at (5.16,-.70) {$-\delta$};
  \node[lab] at (2.80,.36) {$Q$};
  \node[lab] at (2.80,-1.20) {$z=0$};
\end{scope}

\begin{scope}[xshift=6.45cm]
  \node[head] at (2.80,1.53)
    {(b) In the surgered complement};

  \fill[black!5] (.50,-.70) rectangle (5.10,.70);
  \draw[guide] (.50,-.70) rectangle (5.10,.70);

  \draw[black!55,fill=white,line width=.7pt]
    (1.20,0) circle[radius=2pt];
  \draw[black!55,fill=white,line width=.7pt]
    (4.40,0) circle[radius=2pt];

  \node[lab,below=3pt] at (1.20,0) {$E_0$};
  \node[lab,below=3pt] at (4.40,0) {$E_1$};

  \draw[recipient,rounded corners=1.6pt]
    (-.08,-.70)--(2.80,-.70)--(2.80,.70)--(-.08,.70);
  \node[lab,right=3pt] at (2.80,.32) {$\beta_a$};

  \draw[flow] (.65,1.00)--(4.95,1.00)
    node[midway,above,lab] {$a$ increasing};

  \node[lab,below] at (.50,-.79) {$-\delta$};
  \node[lab,below] at (2.80,-.79) {$a$};
  \node[lab,below] at (5.10,-.79) {$1+\delta$};
  \node[lab] at (2.80,-1.20) {$z=0$};
\end{scope}

\begin{scope}[yshift=-3.48cm]
  \node[head] at (2.80,1.57)
    {(c) Through a foot, $u=i$, $v=0$};

  \fill[black!20] (1.12,0) circle[radius=.98cm];
  \draw[guide] (1.12,0) circle[radius=.77cm];
  \fill[black!75] (1.12,0) circle[radius=.29cm];
  \node[lab,text=white] at (1.12,0) {$\rho$};

  \fill[black!20] (4.48,0) circle[radius=.98cm];
  \fill[white] (4.48,0) circle[radius=.77cm];
  \draw[line width=.95pt] (4.48,0) circle[radius=.77cm];
  \fill[black!75] (4.48,0) circle[radius=.29cm];
  \node[lab,text=white] at (4.48,0) {$\rho$};

  \draw[flow] (2.28,0)--(3.32,0)
    node[midway,above,lab] {surgery};

  \node[lab] at (1.12,-1.19) {old disk $E_i$};
  \node[lab] at (4.48,-1.19) {tube seam $\|z\|=1$};

  \draw[black!70,line width=.5pt]
    (4.48,.77)--(4.96,1.11)--(5.35,1.11);
  \node[lab,above] at (5.14,1.11) {$1$};

  \node[lab] at (2.80,-1.57)
    {recipient radius $0<\rho<1$};
\end{scope}

\begin{scope}[xshift=6.45cm,yshift=-3.48cm]
  \node[head] at (2.80,1.57)
    {(d) Trace height};

  \draw[flow] (.16,-1.46)--(.16,1.30)
    node[above,lab] {$h$};

  \fill[black!18] (.52,-1.35) rectangle (1.54,-.99);
  \fill[black!8]  (.52,-.39) rectangle (1.54,.39);
  \fill[black!18] (.52,.99) rectangle (1.54,1.35);
  \draw[black!60] (.52,-1.35) rectangle (1.54,1.35);

  \draw[line width=.85pt] (.44,-.67)--(1.62,-.67);
  \draw[line width=.85pt] (.44,.67)--(1.62,.67);

  \node[lab,right] at (1.80,-1.17) {incoming collar fixed};
  \node[lab,right] at (1.80,-.67) {donor saddle $\alpha$};
  \node[lab,right] at (1.80,.11)
    {regular sheet $F_\alpha$};
  \node[lab,right] at (1.80,-.15)
    {transition $\phi_{s\lambda(h)}$};
  \node[lab,right] at (1.80,.67) {recipient saddle $\beta$};
  \node[lab,right] at (1.80,1.17) {outgoing motion $\phi_s$};

  \draw[flow] (1.03,-.28)--(1.03,.28);
\end{scope}

\end{tikzpicture}%
}
\caption{A pass of $\beta$ through a distinct donor $\alpha$.
In (a) the filled points are the centers of the old attaching
disks. The dashed tip and the solid U-shaped path differ by the
boundary of $Q$, whose short sides extend beyond both feet.
In (b) the open circles mark deleted sheet points. The finger
can move in the complement of the surgered sheet.
Panel (c) shows a two-dimensional section in the $z$-directions
at either foot. Gray denotes the old or remaining sheet and
the dark disk denotes the recipient at the crossing time.
Before surgery the dark disk lies in the attaching-disk
interior. After surgery it is separated from the tube seam by
$1-\rho$. In (d) the ambient isotopy is switched on between
the two saddles. Its restriction to the outgoing boundary
can be nontrivial.}
\label{fig:keychain-pass}
\end{figure}

\begin{lemma}\label{lem:pass}
Let $n\ge 2$, and let $\alpha,\beta$ be two distinct fusion handles on a pre-surgery link $F\subset M$. One handle pass of $\beta$ through $\alpha$, together with simple presentation isotopies fixing $F$ and sufficiently short foot collars pointwise, can implement the transport change
\begin{equation}\label{eq:pass-transport}
p_\beta \longmapsto c R_\alpha^\epsilon c^{-1} p_\beta, \qquad \epsilon\in\{+1,-1\},
\end{equation}
for any prescribed $c\in\pi_1(M\setminus F,x_0)$, while leaving both attaching disks of $\beta$ and all other handles unchanged. Here $R_\alpha$ denotes the donor's current meridian relation~\eqref{eq:meridian-rel}.
\end{lemma}

\begin{proof}
Refer to Figure~\ref{fig:keychain-pass}, panels~(a)--(c). Choose smooth local coordinates $(u,z,v)\in\R\times\R^n\times\R$ on a neighborhood of the geometric donor $\alpha$ extended slightly beyond every face so that
\[
\alpha = [0,1]\times D^n\times\{0\},
\]
where $D^n=\{z\in\R^n : \|z\|\le 1\}$, the $q$-foot of $\alpha$ is $E_0=\{0\}\times D^n\times\{0\}$, the $m$-foot of $\alpha$ is $E_1=\{1\}\times D^n\times\{0\}$, and the intersection of $F$ with the chart consists of the two parallel $n$-disks $\{0\}\times D_{1+2\delta}^n\times\{0\}$ and $\{1\}\times D_{1+2\delta}^n\times\{0\}$ for a small $\delta>0$ (shown extending beyond $\|z\|=1$ in grey on the left of panel~(c)). Because $\alpha$ is oriented compatibly with $F$, the two parallel $n$-planes of $F$ in the chart carry opposite orientations. Performing surgery on $\alpha$ deletes the open attaching disks $\interior E_0$ and $\interior E_1$ from $F$ and inserts the lateral tube
\[
C_\alpha = [0,1]\times\partial D^n\times\{0\}
\]
along the tube seam $\|z\|=1$ (right half of panel~(c)), producing the surgered sheet $F_\alpha$.

Inside the $(u,v)$-slice at $z=0$, consider the extended longitudinal rectangle
\begin{equation}\label{eq:extended-rect}
Q := [-\delta,1+\delta]\times\{0\}\times[-\delta,\delta].
\end{equation}
Extending $Q$ longitudinally to $-\delta$ and $1+\delta$ past both feet is essential: if $Q$ terminated at $u=0$ and $u=1$, its short vertical sides would intersect $F$. With~\eqref{eq:extended-rect}, $\partial Q$ is completely disjoint from $F$, $\interior Q$ intersects $F$ transversely in the two attaching-disk centers $(0,0,0)$ and $(1,0,0)$ with opposite meridian signs, and the entire rectangle $Q$ is completely disjoint from $F_\alpha$ (including its seam $C_\alpha$ at $\|z\|=1$; panel~(b)). Orient the $(u,v)$-plane so that a counterclockwise circuit of $\partial Q$ encloses $+m$ around $(1,0,0)$ and $q^{-1}$ around $(0,0,0)$. Traversing $\partial Q$ counterclockwise from $(+\tfrac{\delta}{2},0,-\delta)$ along the lower edge runs parallel to $\alpha$ to $u=1+\delta$, links $E_1$ positively ($m$), returns parallel to $\alpha$ to $u=-\delta$, and links $E_0$ negatively ($q^{-1}$), thereby representing $p_\alpha m p_\alpha^{-1} q^{-1} = R_\alpha$ up to its basing path to $x_0$. Equivalently, split the rectangle by a vertical cut between the centers and cancel the two copies of the cut. Starting on the left edge instead changes the basing. Reversing the sense of traversal gives the inverse class.

We explain the approach to this rectangle, since general position alone would not avoid thick handles of codimension one. Start on a short interior core segment of $\beta$, narrowing it in its product chart by a radial taper, and leave along a transverse direction. An approach arc with any required relative class in $M\setminus F$ can be made disjoint from all the handles except at departure. First arrange finitely many transverse interior crossings away from the rims. At each crossing detour on one side along the handle out to its free lateral boundary, around that boundary and back on the opposite side. The detour is homotopic to the crossing in $M\setminus F$ by the thin strip along the chosen path to the boundary. The strip can stay off $F$ and the other handles. This works for reentries into $\beta$ as well. Perturb the resulting arc rel ends to an embedding by general position. We can prescribe a straight final approach on the continuation of the negative $u$-axis. For instance first end on that axis just beyond the donor and avoid the remaining short axis segment by general position. Shrink the transverse sweep widths and longitudinal extensions after this choice. The rest of the approach is compact and disjoint from the donor and that final segment.

Pull a doubled finger along this whisker $\omega$. More explicitly, in a tube about the approach use two close parallel strands joined by a rounded tip, increasing their common length from a small bend of the departing core segment. The tip moves along the approach, and the two long sides can be taken at opposite small offsets in one transverse direction. In the final straight part these offsets are $v=\pm\delta$. The order can be chosen either way since the offset direction along an interval can interpolate between either prescribed pair of end directions. Thicken in the remaining $n$ directions, choosing the disk frames continuously from the departing patch, so that the two returning strands belong to one bent product strip. In the donor chart the disks are parallel to the $z$-plane. In a tube these are just rounded planar bends times small disks, with taper at the base of the finger. Start the bend and do the rounding away from the fixed collars. This produces an isotopy through embedded handles off $F$, supported off the other handles, hence a simple isotopy by extension. In particular the recipient's end charts have not changed.

Choose $0<\rho<1$ sufficiently small. Sweep the tip for $a\in[-\delta,1+\delta]$ using the straight patch
\[
\{a\}\times D_\rho^n\times[-\delta,\delta],
\]
joined to the two longitudinal strands along $[-2\delta,a]\times D_\rho^n\times\{\pm\delta\}$, with a fixed lead-in to the left of $Q$, with corners smoothly rounded away from $v=0$ (panels~(a) and~(b)). Throughout this sweep:
\begin{itemize}
\item both attaching disks of $\beta$ remain fixed;
\item $\beta_a$ in the sweep box has transverse clearance at least $1-\rho > 0$ from the lateral seam $C_\alpha=[0,1]\times\partial D^n\times\{0\}$ and misses $F\setminus(\interior E_0\sqcup\interior E_1)$ and all spectator handles; and
\item the total subset of $\alpha$ swept by $\beta_a$ is $[0,1]\times D_\rho^n\times\{0\} \subset [0,1]\times\interior D^n\times\{0\}$, crossing at $a=0$ and $a=1$ the \emph{entire concentric smaller $n$-disks} $\{0\}\times D_\rho^n\times\{0\}\subset\interior E_0$ and $\{1\}\times D_\rho^n\times\{0\}\subset\interior E_1$ (panel~(c)).
\end{itemize}
Every contact therefore lies strictly inside the permitted donor subset $[0,1]\times\interior D^n$ of Definition~\ref{def:rel-moves}(2). (If one prefers a generic family in which the crossing with each foot $E_i$ occurs through $(n-1)$-dimensional slices rather than simultaneously across the $n$-disk $\{i\}\times D_\rho^n\times\{0\}$, replacing $u=a$ near $v=0$ by the tilted plane $u=a+\varepsilon z_1$ with $0<\varepsilon\rho<\delta/4$, tapered smoothly to $u=a$ near $a\in\{-\delta,1+\delta\}$ and $v=\pm\delta$, resolves the coincidence into successive slices inside $[0,1]\times D_\rho^n\times\{0\}$ without altering the central section $z=0$ or the homotopy class of the core.)

The final tip path followed by the reverse initial path traces $\partial Q$ up to rounding and a change of basepoint. The preparatory finger retracts in $M\setminus F$. Let $b$ be the path from $x_0$ to the tip including the basing, recipient prefix and outward approach, and $b_0$ a basing of the oriented circuit giving $R_\alpha$. The unchanged recipient suffix cancels in $p'_\beta p_\beta^{-1}$. Thus this difference is the conjugate of $R_\alpha^\epsilon$ by $[b b_0^{-1}]$. Prescribe $[b b_0^{-1}]=c$ by the choice of approach, and choose the strand order to give $\epsilon$. This proves~\eqref{eq:pass-transport}.
\end{proof}

\subsection{Relative trace isotopy under a pass}\label{subsec:trace-isotopy}
An algebraic change of relation words does not automatically imply ambient isotopy of embedded cobordisms in $M\times[0,1]$. We therefore supply an explicit height-dependent ambient isotopy of the completed trace.

\begin{lemma}\label{lem:pass-trace}
Every simple presentation isotopy of handles fixing the pre-surgery link $F=L_n\sqcup B_1\sqcup\dots\sqcup B_k$ pointwise, and every handle pass constructed in Lemma~\ref{lem:pass}, using the same birth caps and transported saddle charts, preserves the smooth ambient isotopy class of the embedded trace in $M\times[0,1]$ relative to an incoming collar $M\times[0,\varepsilon]$, with the outgoing boundary $M\times\{1\}$ free.
\end{lemma}

\begin{proof}
Refer to Figure~\ref{fig:keychain-pass}, panel~(d). Consider first a handle pass of $\beta$ through a distinct donor $\alpha$. Before and after the pass, all fusion handles are pairwise disjoint, so their index-one saddle surgeries in $M\times[0,1]$ have pairwise disjoint spatial supports above the birth height $h_{\mathrm{birth}}\in(\varepsilon,1)$. By smooth reparametrization of heights on those disjoint spatial supports (which is realized by an ambient isotopy of $M\times[0,1]$ fixing $M\times([0,h_{\mathrm{birth}}]\cup[1-\varepsilon_1,1])$ pointwise), arrange the donor saddle $\alpha$ at height $h_\alpha > h_{\mathrm{birth}}$, followed by a regular product interval $[h_1,h_2]\subset(h_\alpha,h_\beta)$, followed by the recipient saddle $\beta$ at height $h_\beta$, with all spectator saddles placed outside $[h_\alpha-\eta,h_\beta+\eta]$ (say above $h_\beta$).

On the regular height interval $[h_1,h_2]$, the level slice of the trace is $F_\alpha$ (or $F$ surgered along $\alpha$ and any lower spectators whose supports are disjoint from the pass). Crucially, the interiors $\interior E_0$ and $\interior E_1$ of the donor's attaching disks have \emph{already been removed} by the $\alpha$-saddle at height $h_\alpha < h_1$. Consequently, the moving part of the finger sweep $\{\beta_a\}_{a\in[-\delta,1+\delta]}$ of Lemma~\ref{lem:pass} takes place inside $M\setminus F_\alpha$, fixing $\beta$'s attaching collars and staying disjoint from all spectator handles. By the isotopy extension theorem~\cite[Chapter~8, Theorem~1.3, p.~180]{Hir76}, this sweep extends to a smooth ambient isotopy $\{\phi_s\}_{s\in[0,1]}$ of $M$ ($\phi_0=\mathrm{id}_M$) supported strictly outside a neighborhood of $F_\alpha$, $\beta$'s fixed foot collars, and all spectator handles.

Choose a smooth cutoff function $\lambda\colon[0,1]\to[0,1]$ such that $\lambda(h)=0$ for $h\le h_1$ and $\lambda(h)=1$ for $h\ge h_2$, and define for each $s\in[0,1]$ the map
\begin{equation}\label{eq:trace-cutoff}
\Psi_s\colon M\times[0,1]\longrightarrow M\times[0,1], \qquad
\Psi_s(b,h) := \bigl(\phi_{s\lambda(h)}(b),\,h\bigr).
\end{equation}
Each $\Psi_s$ is a smooth level-preserving diffeomorphism with smooth inverse $(b,h)\mapsto(\phi_{s\lambda(h)}^{-1}(b),h)$, and $\Psi_0=\mathrm{id}_{M\times[0,1]}$. For $h\le h_1$ (in particular on the incoming collar $M\times[0,\varepsilon]$, the births, and the $\alpha$-saddle), $\Psi_s(b,h)=(b,h)$ is the identity. On the transition slab $M\times[h_1,h_2]$, the trace is the product $F_\alpha\times[h_1,h_2]$, and because $\phi_\tau$ fixes $F_\alpha$ pointwise for every $\tau\in[0,1]$, $\Psi_s$ maps $F_\alpha\times[h_1,h_2]$ identically onto itself. For $h\ge h_2$, $\Psi_s(b,h)=(\phi_s(b),h)$ carries the $\beta$-saddle, any higher spectator saddles (which lie outside $\supp(\phi_s)$), and the outgoing continuation to those of the post-pass presentation. Restoring the original saddle height order on disjoint supports completes the trace isotopy for the pass.

The exact same formula~\eqref{eq:trace-cutoff}, taking $[h_1,h_2]$ to be a regular interval immediately above $h_{\mathrm{birth}}$ and below all fusion saddles for an ambient isotopy $\phi_s$ fixing $F$ pointwise, realizes every preparatory and final simple presentation isotopy of Proposition~\ref{prop:simultaneous-handles}(2). Notice that at the top boundary $h=1$, $\Psi_1(b,1)=(\phi_1(b),1)$ moves the outgoing link by $\phi_1$.
For clarity about the saddle choices, in a product handle chart use a standard saddle movie rotationally symmetric in the disk variable. Its central height has one negative core direction and positive disk directions, and the transition to product ends can be chosen in the core and radial variables. A change of disk frame depending on the core coordinate preserves that model. A smooth variation of product embeddings fixed near the feet gives a smooth family of such movies: extend the charts across the free faces and a little in the normal direction by collars and tubular neighborhoods, shrinking their widths uniformly. Choices of these extensions agreeing on the handle can be interpolated after shrinking, using the positive normal direction and linearization in the normal coordinate. The time-dependent rotations at the end of Proposition~\ref{prop:simultaneous-handles} thus do not require a twist of the saddle. In particular we can use the product charts transported by each finger, and compare them with the chosen final models by the shrinking and expansion in that proposition. All assertions here concern the explicit isotopies above. We do not infer a trace isotopy fixing the incoming collar from a general returning motion.
\end{proof}

\subsection{Smooth local birth-saddle cancellation}\label{subsec:local-cancel}
To pass between the original two-birth presentations and their three-birth stabilizations, we record an explicit localized Morse cancellation model verifying that localization creates no unintended critical points or self-intersections.

\begin{lemma}\label{lem:local-cancel}
Adjoining or deleting a standard local cancelling birth-handle pair (Definition~\ref{def:rel-moves}(4)--(5)) preserves the smooth ambient isotopy class of the embedded trace in $M\times[0,1]$ relative to an incoming collar $M\times[0,\varepsilon]$.
\end{lemma}

\begin{proof}
Work inside the local $(n+2)$-ball $B_{\mathrm{loc}}\subset M$ on a regular height slab above the incoming collar where the existing trace is a product patch. Choose local spatial coordinates $(u,z,w)\in\R^n\times\R\times\R$ on $B_{\mathrm{loc}}$ and shift and rescale the local trace height $h$ to $s\in[-3a,3a]$ so that the product patch is parametrized by
\[
(u,s) \longmapsto \bigl(u,\,0,\,0,\,h=s\bigr) \in \R^n\times\R\times\R\times\R.
\]
Fix positive constants $a,b$ satisfying
\[
0 < a \le \frac{1}{8}, \qquad 4b^2 \le \frac{a}{4}.
\]
First choose smooth outer cutoffs $\tilde{\xi}(s),\tilde{\zeta}(u)\in[0,1]$ equal to $1$ on $\{|s|\le 2a\}$ and $\{\|u\|\le 2b\}$ and supported in $\{|s|<\tfrac{5}{2}a\}$ and $\{\|u\|<\tfrac{5}{2}b\}$. For $\tau\in[0,1]$, the spatial tilt
\[
(u,s) \longmapsto \bigl(u,\,\tau\tilde{\xi}(s)\tilde{\zeta}(u)s,\,0,\,s\bigr)
\]
is a smooth isotopy of proper embeddings (every slice $h=s$ is a graph over $u$) agreeing with the original product patch outside $\{|s|<\tfrac{5}{2}a,\,\|u\|<\tfrac{5}{2}b\}$ and taking the form $(u,s)\mapsto(u,s,0,s)$ on $\{|s|\le 2a,\,\|u\|\le 2b\}$ at $\tau=1$.

Next choose smooth inner cutoffs $\xi(s),\zeta(u)\in[0,1]$ such that $\xi(s)=1$ for $|s|\le a$, $\supp(\xi)\subset(-2a,2a)$, and $\xi$ is even and nonincreasing in $|s|$ (so $\operatorname{sgn}(s)\xi'(s)\le 0$ everywhere), while $\zeta(u)=\psi(\|u\|^2)$ for a smooth nonincreasing function $\psi\colon[0,\infty)\to[0,1]$ satisfying $\psi(r)=1$ for $r\in[0,b^2]$, $0<\psi(r)<1$ for $r\in(b^2,\tfrac{7}{2}b^2)$, and $\psi(r)=0$ for $r\ge \tfrac{15}{4}b^2$. For $|\mu|\le a^2\le\tfrac{1}{64}$, define on the entire patch
\begin{equation}\label{eq:local-morse}
H_\mu(u,s) := s + \xi(s)\zeta(u)\bigl(s^3 - (1+\mu)s + \|u\|^2\bigr),
\end{equation}
and consider the map $\Phi_\mu(u,s) := \bigl(u,\tilde{\xi}(s)\tilde{\zeta}(u)s,0,H_\mu(u,s)\bigr)$.

We first verify embeddedness. Wherever the height changes, the spatial coordinates include $(u,s)$, and beyond the inner box the original height $s$ is retained. To compare the two regions put $\theta=\xi(s)\zeta(u)$. If $|s|<2a$ and $\|u\|<2b$, then
\[
 H_\mu=(1-\theta)s+\theta(s^3-\mu s+\|u\|^2),
 \qquad
 |s^3-\mu s+\|u\|^2|\le 10a^3+4b^2< a .
\]
Thus $|H_\mu|<2a$ by convexity. At fixed $u$ this excludes coincidences with $|s'|\ge2a$, and in the inner box equality of the $z$-coordinates forces equality of $s$. The differential has full rank by the same spatial coordinates in the box and by $(u,h)$ outside. Write $B_\mu=s^3-(1+\mu)s+\|u\|^2$.

We now locate all critical points of $H_\mu$:
\begin{enumerate}
\item Outside $\{|s|<2a,\,\|u\|<2b\}$, $H_\mu(u,s)=s$ has $\partial_s H_\mu = 1 > 0$.
\item On $\{a\le |s|\le 2a,\,\|u\|<2b\}$, for $s\in[a,2a]$ our bounds $a\le\tfrac{1}{8}$, $4b^2\le\tfrac{a}{4}$, $|\mu|\le a^2\le\tfrac{1}{64}$ give
\[
B_\mu(u,s) \le 8a^3 - (1-a^2)a + 4b^2 \le \frac{a}{8} - \frac{63a}{64} + \frac{a}{4} = -\frac{39a}{64} < 0,
\]
whereas for $s\in[-2a,-a]$ they give $B_\mu(u,s)\ge -8a^3+(1-a^2)a \ge \tfrac{55a}{64} > 0$. Because $\operatorname{sgn}(s)\xi'(s)\le 0$, we have $\xi'(s)B_\mu(u,s)\ge 0$ everywhere on $a\le |s|\le 2a$. Since $3s^2-\mu \ge 3a^2-a^2 = 2a^2 > 0$ there, with $\theta=\xi(s)\zeta(u)\in[0,1]$ we obtain
\[
\partial_s H_\mu(u,s) = (1-\theta) + \theta(3s^2-\mu) + \zeta(u)\xi'(s)B_\mu(u,s) \ge \min(1,2a^2) = 2a^2 > 0.
\]
\item On the compact $u$-cutoff annulus $K := \{|s|\le a,\,b\le\|u\|\le 2b\}$, we have $\xi(s)=1$. At $\mu=0$, $\partial_s H_0(u,s)=(1-\zeta(u))+3\zeta(u)s^2$ is a sum of two nonnegative terms and vanishes only when $\zeta(u)=1$ and $s=0$; on $K$, $\zeta(u)=1$ holds exclusively on the sphere $\|u\|=b$ (where $\psi'(b^2)=0$), and at $s=0,\|u\|=b$ we have $\nabla_u H_0(u,0)=2u\neq 0$. Hence $\|dH_0\|>0$ everywhere on the compact set $K$, so choosing $\mu_0\in(0,a^2]$ sufficiently small ensures $\|dH_\mu\|>0$ on $K$ for all $|\mu|\le\mu_0$.
\item On the central box $\{|s|\le a,\,\|u\|\le b\}$, $\xi(s)=\zeta(u)=1$ and
\begin{equation}\label{eq:central-cubic}
H_\mu(u,s) = s^3 - \mu s + \|u\|^2.
\end{equation}
\end{enumerate}

For $-\mu_0\le\mu < 0$, $\partial_s H_\mu = 3s^2-\mu > 0$ on the central box as well. On the inner annulus it is $(1-\zeta)+\zeta(3s^2-\mu)>0$, and for every $\sigma\in[0,1]$ the linear homotopy $(1-\sigma)s+\sigma H_\mu(u,s)$ has positive $s$-derivative $(1-\sigma)+\sigma\partial_s H_\mu$ everywhere while remaining embedded; reversing $\sigma$ from $1$ to $0$ and then untucking the spatial tilt $\tau$ from $1$ to $0$ isotopes $\Phi_\mu$ ($\mu<0$) smoothly back to the original product patch.

For $0 < \mu \le \mu_0$, $\sqrt{\mu} \le a$, and~\eqref{eq:central-cubic} has exactly two critical points:
\begin{itemize}
\item $p_0 = (u=0,\,s=+\sqrt{\mu/3})$ at lower height $h_0 = -2(\mu/3)^{3/2} < 0$, with Hessian $\operatorname{diag}(+6\sqrt{\mu/3},2I_n)$ of \emph{Morse index~$0$} (a standard spherical birth); and
\item $p_1 = (u=0,\,s=-\sqrt{\mu/3})$ at higher height $h_1 = +2(\mu/3)^{3/2} > 0$, with Hessian $\operatorname{diag}(-6\sqrt{\mu/3},2I_n)$ of \emph{Morse index~$1$} (an index-one fusion saddle).
\end{itemize}
Take $\mu_0$ smaller if necessary so $2(\mu_0/3)^{3/2}<b^2$ and $\sqrt{\mu_0}<a$. At level zero the central equation is $\|u\|^2=s(\mu-s^2)$. The component $0\le s\le\sqrt{\mu}$ lies entirely in the central box. Dividing $u$ by $\sqrt{\sqrt{\mu}+s}$ identifies it with the round sphere $\|u'\|^2=s(\sqrt{\mu}-s)$. It is split from the old sheet. At $u=0$ the old branch is $s=-\sqrt\mu$ with positive $s$-derivative. As $u$ varies, the old branch can run into the cutoff region. More generally, throughout the inner $s$-range the polynomial is
\[
 \zeta s^3+(1-(1+\mu)\zeta)s+\zeta\|u\|^2 .
\]
For $u\ne0$ and $\zeta>0$ it has a unique negative root on the full line, with positive derivative there, by its single possible extremum on the negative axis. If that root falls below $-a$, the strictly increasing outer strip supplies its continuation. No extra positive roots occur for $\|u\|\ge b$, since after division by $\zeta>0$ the cubic on $s\ge0$ is at least $\|u\|^2-2(\mu/3)^{3/2}$. For $\zeta=0$ the old sheet is $s=0$. Thus the old patch is a smooth graph through to the unchanged exterior.

The short interval $u=0$, $-\sqrt{\mu}\le s\le0$ at level zero joins the two sheets in the spatial chart and is the projected descending core of the index-one saddle. Its interior misses both, and it enters a small ball about the sphere just once. The sphere and this short handle give the standard local pair: straighten the old graph in a neighborhood disjoint from the sphere, and use round transverse disks on the connecting interval. Near the two critical points the Morse charts give the usual cap and saddle. On the intervening regular slabs a vector field tangent to the trace with height derivative one identifies the levels, and the resulting spatial isotopies extend ambiently. In particular one can use this movie as the local model in Definition~\ref{def:rel-moves}, with the regular levels identified by these charts. For a patch on an existing birth choose the slab above its birth. Other disjoint saddles can be moved higher, and the new cap may be placed below them all.

Varying $\mu$ through zero gives an isotopy of embeddings relative to the outer collar. Then undo the negative-parameter deformation and the tilt as above. Isotopy extension~\cite[Chapter~8, Theorem~1.3]{Hir76} gives the ambient isotopy supported away from the incoming collar.
\end{proof}

\section{The twelve-pass stabilized equivalence}\label{sec:twelve-passes}

We now adjoin one standard local cancelling pair $(S_Z,H_Z)$ to $P_0$ inside a small local stabilization ball $B_Z\subset M$ meeting $K_3$ in a single standard $n$-disk patch and disjoint from $K_1,K_2,S_A,S_B$ and the two handles of $P_0$. Reserve $B_Z$ before choosing the second presentation. Base $x,y,A,B$ and the main foot connectors outside $B_Z$. Take the meridian $t$ at the boundary of the patch and continue its basing along a peripheral path to the short third handle and through that handle to base $Z$. One can do this in the original free product marking: removing the ball with its single standard disk from the old complement does not change $\pi_1$. Indeed the common boundary complement and the ball minus the disk both have cyclic fundamental group on the same meridian and inclusion induces an isomorphism. In the new ball the splitting sphere contributes a free cyclic factor and the old disk meridian survives, by the same van Kampen calculation. Thus the old outside group embeds as the specified factor of $G*\langle Z\rangle$, and the local joining arc bases its extra generator. Read the third handle $H_Z$ from its $S_Z$-foot ($q=Z$) toward its $K_3$-foot ($m=t$), opposite to the incidence direction of the two main handles in~\eqref{eq:p0-p1}, so that its initial transport is $p_Z=1$ and its meridian relation at transport $p_Z$ is
\[
R_Z = R(p_Z;t,Z) = p_Z t p_Z^{-1} Z^{-1}.
\]
In $G*\langle Z\rangle = H*\langle A\rangle*\langle B\rangle*\langle Z\rangle$, set
\[
a := Ax^{-1}, \qquad b := By^{-1}, \qquad s := Z^{-1}\kappa t\kappa^{-1}.
\]

\begin{figure}[tbp]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  x=1cm,y=1cm,
  font=\small,
  line cap=round,line join=round,
  link/.style={draw=black,line width=.8pt},
  attachment/.style={draw=black!65,densely dotted,line width=.8pt},
  birth/.style={
    draw=black,circle,fill=white,
    minimum size=3.9mm,inner sep=0pt,
    font=\scriptsize
  },
  stagearrow/.style={
    -{Stealth[length=2mm]},line width=.65pt
  },
  lab/.style={font=\scriptsize,inner sep=1pt}
]

\foreach \X/\pa/\pz/\last in {
  0cm/1/1/0,
  2.90cm/1/\kappa/0,
  5.80cm/s/\kappa/0,
  8.70cm/s/1/0,
  11.60cm/g/1/1
}{
  \begin{scope}[xshift=\X]

    \draw[link] (0,0) circle[radius=.56cm];

    \begin{scope}[xshift=-.56cm]
      \draw[link] (0,0) circle[radius=.29cm];
      \draw[link,preaction={draw=white,line width=3.2pt}]
        (-95:.29cm) arc (-95:-55:.29cm);
    \end{scope}

    \begin{scope}[xshift=.56cm]
      \draw[link] (0,0) circle[radius=.29cm];
      \draw[link,preaction={draw=white,line width=3.2pt}]
        (85:.29cm) arc (85:125:.29cm);
    \end{scope}

    \draw[link,preaction={draw=white,line width=3.2pt}]
      (137:.56cm) arc (137:162:.56cm);
    \draw[link,preaction={draw=white,line width=3.2pt}]
      (-43:.56cm) arc (-43:-18:.56cm);

    \ifnum\last=1\relax
      \draw[dashed,line width=.7pt]
        (.895,-.58024) circle[radius=.43cm];
    \fi

    \draw[attachment] (0,.56)--(0,.99);
    \draw[attachment] (-.705,-.25115)--(-.99,-.74478);
    \draw[attachment] (.705,-.25115)--(.99,-.74478);

    \node[birth] at (0,.99) {$A$};
    \node[birth] at (-.99,-.74478) {$B$};
    \node[birth] at (.99,-.74478) {$Z$};

    \node at (0,-1.38) {$(\pa,\pa,\pz)$};
  \end{scope}
}

\foreach \X/\stage/\count/\direction in {
  0cm/I/4/{\{A,B\}\to Z},
  2.90cm/II/2/{Z\to\{A,B\}},
  5.80cm/III/4/{\{A,B\}\to Z},
  8.70cm/IV/2/{Z\to\{A,B\}}
}{
  \begin{scope}[xshift=\X]
    \draw[stagearrow] (.36,.94)--(2.54,.94);
    \node[lab,above] at (1.45,1.00)
      {$\mathrm{\stage}\quad\count$};
    \node[lab,below] at (1.45,.88)
      {$\direction$};
  \end{scope}
}

\end{tikzpicture}%
}
\caption{The four stages after adjoining the local $Z$-pair.
The classical keychain templates specify the fixed incoming link
by spinning. The center ring has meridian $x$, the left key has
meridian $y$, and the right key has meridian $t$.
The lettered circles represent spherical births.
Dotted connectors record the attaching components only.
The triples give the actual based transport paths
$(p_A,p_B,p_Z)$ and are essential parts of the diagram.
Each arrow lists the stage and its number of passes, with
the donor or donors directed toward the recipient or recipients.
The passes are executed in the order given in the text.
In the final column the dashed ball contains the restored
standard $Z$-pair and a patch of $K_3$. The other two handles
are chosen outside this ball.}
\label{fig:keychain-stages}
\end{figure}

In Table~\ref{tab:twelve-passes}, each instruction triple $(D,\epsilon,c)$ with donor $D\in\{A,B,Z\}$, sign $\epsilon\in\{+,-\}$, and conjugator $c\in G*\langle Z\rangle$ directs the active recipient handle to execute one pass through $D$ via Lemma~\ref{lem:pass}, prepending $c R_D^\epsilon c^{-1}$ to the recipient's current transport path, where $R_D$ is the donor's \emph{current} meridian relation at the moment that pass is performed. The resulting four stages are depicted schematically in Figure~\ref{fig:keychain-stages}.

\begin{table}[tbp]
\centering
\caption{Chronological twelve-pass schedule transforming the stabilized presentation $P_0^+$ with transports $(1,1,1)$ into the stabilized presentation $P_1^+$ with transports $(g,g,1)$.}\label{tab:twelve-passes}
\footnotesize
\begin{tabular}{@{}llp{0.44\linewidth}lr@{}}
\toprule
Stage & Recipient & Chronological instructions $(D,\epsilon,c)$ & End paths & Passes \\
\midrule
Initial & --- & --- & $(1,1,1)$ & $0$ \\
I & $Z$ & $(B,-,1)$, $(A,-,y)$, $(B,+,x)$, $(A,+,1)$ & $(1,1,\kappa)$ & $4$ \\
II & $A$, then $B$ & $(Z,+,Z^{-1})$ on each & $(s,s,\kappa)$ & $6$ \\
III & $Z$ & $(A,-,s^{-1})$, $(B,-,s^{-1}x)$, $(A,+,s^{-1}y)$, $(B,+,s^{-1})$ & $(s,s,1)$ & $10$ \\
IV & $A$, then $B$ & $(Z,-,Z^{-1})$ on each & $(g,g,1)$ & $12$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:twelve-passes}
Executing the twelve chronological handle passes of Table~\ref{tab:twelve-passes} from $(p_A,p_B,p_Z)=(1,1,1)$, followed by one simultaneous relative handle isotopy fixing short subcollars at all six feet, produces the stabilized presentation $P_1^+$ in which the two main handles lie outside $B_Z$ with transports $(g,g)$ and $(S_Z,H_Z)$ is restored to its isolated local configuration inside $B_Z$. Each geometric pass changes the recipient's meridian relation by two signed conjugate-row multiplications, for twenty-four signed conjugate-row multiplications in total. In particular, assertions~(1) and~(2) of Theorem~\ref{thm:main} hold.
\end{proposition}

\begin{proof}
Every instruction in Table~\ref{tab:twelve-passes} uses a donor distinct from its recipient, so Lemma~\ref{lem:pass} realizes each step geometrically with fixed germs at all six feet. We verify the four stage endpoints in $G*\langle Z\rangle$:
\begin{enumerate}
\item \emph{Stage~I.} Substituting $A=ax$ and $B=by$ into $\kappa=[A,B]$ and using $xy=yx$ gives the four-conjugate factorization
\begin{equation}\label{eq:comm-four}
\kappa = ax\cdot by\cdot x^{-1}a^{-1}\cdot y^{-1}b^{-1}
= a\,(\cc{x}{b})\,\bigl(xyx^{-1}a^{-1}y^{-1}\bigr)\,b^{-1}
= a\,(\cc{x}{b})\,(\cc{y}{a^{-1}})\,b^{-1}.
\end{equation}
During Stage~I the main transports remain $(p_A,p_B)=(1,1)$, so $R_A=a$ and $R_B=b$. Because each pass prepends its factor on the left of $p_Z$, executing $(B,-,1)$, $(A,-,y)$, $(B,+,x)$, and $(A,+,1)$ in chronological order forms
\[
p_Z = a\cdot \cc{x}{b}\cdot \cc{y}{a^{-1}}\cdot b^{-1}\cdot 1 = \kappa.
\]
\item \emph{Stage~II.} At the end of Stage~I, the third handle has relation $R_Z = \kappa t\kappa^{-1}Z^{-1}$. Conjugating $R_Z$ by $Z^{-1}$ yields
\[
\cc{Z^{-1}}{R_Z} = Z^{-1}(\kappa t\kappa^{-1}Z^{-1})Z = Z^{-1}\kappa t\kappa^{-1} = s.
\]
Applying $(Z,+,Z^{-1})$ once to $A$ and once to $B$ (during both of which $p_Z=\kappa$ is unchanged) updates $(p_A,p_B)$ from $(1,1)$ to $(s,s)$.
\item \emph{Stage~III.} At the start of Stage~III, the main relations are
\[
a' := R_A = sAs^{-1}x^{-1}, \qquad b' := R_B = sBs^{-1}y^{-1}.
\]
Since $sAs^{-1}=a'x$ and $sBs^{-1}=b'y$ while $xy=yx$, replacing $(A,B,a,b)$ by $(sAs^{-1},sBs^{-1},a',b')$ in~\eqref{eq:comm-four} yields
\[
s\kappa s^{-1} = [sAs^{-1},sBs^{-1}] = a'\,(\cc{x}{b'})\,(\cc{y}{(a')^{-1}})\,(b')^{-1}.
\]
Inverting both sides and conjugating by $s^{-1}$ gives
\[
\kappa^{-1} = (\cc{s^{-1}}{b'})\,(\cc{s^{-1}y}{a'})\,(\cc{s^{-1}x}{(b')^{-1}})\,(\cc{s^{-1}}{(a')^{-1}}).
\]
Prepending these four factors in reverse order onto $p_Z=\kappa$ by the four Stage~III passes $(A,-,s^{-1})$, $(B,-,s^{-1}x)$, $(A,+,s^{-1}y)$, and $(B,+,s^{-1})$ yields $p_Z = \kappa^{-1}\kappa = 1$.
\item \emph{Stage~IV.} With $p_Z=1$ restored, $R_Z = tZ^{-1}$, so
\[
\cc{Z^{-1}}{R_Z^{-1}} = Z^{-1}(Zt^{-1})Z = t^{-1}Z = (Z^{-1}t)^{-1}.
\]
Because $s = Z^{-1}\kappa t\kappa^{-1} = (Z^{-1}t)g$, applying $(Z,-,Z^{-1})$ to $A$ and then to $B$ prepends $(Z^{-1}t)^{-1}$ to $s$ on each main handle, resulting in $(p_A,p_B,p_Z)=(g,g,1)$.
\end{enumerate}

For the algebraic product count, whenever a pass prepends $h = c R_D^\epsilon c^{-1}$ to a recipient transport $p$,~\eqref{eq:meridian-rel} gives
\begin{equation}\label{eq:row-double-prod}
R(hp;m,q) = hp m p^{-1}h^{-1}q^{-1}
= h\,R(p;m,q)\,\cc{q}{(h^{-1})},
\end{equation}
which expresses the updated recipient row using two multiplications by signed conjugates of the donor row $R_D$ (twenty-four across the twelve passes).

By the marking at the start of this section, $g=[t^{-1},[A,B]]$ has a representative in the outside piece, with its indicated image in the \emph{stabilized} group. Thus we choose the two handles of $P_1$ there by Proposition~\ref{prop:simultaneous-handles}(1), using a small boundary collar to stay strictly outside $B_Z$. Together with the original short $H_Z$ they realize $(g,g,1)$. The thirteen systems (initial and after each pass) have product descriptions agreeing on common short collars: transport the initial product charts in each preparation and finger sweep, stationary near the feet. The chosen target charts also agree there. Proposition~\ref{prop:simultaneous-handles}(2) therefore carries the last system to this target fixing $F^+=L_n\sqcup S_A\sqcup S_B\sqcup S_Z$ and neighborhoods of short subcollars. There are only finitely many steps, so all shortenings leave positive lengths. This proves Theorem~\ref{thm:main}(2), including actual geometric isolation as drawn in the last column of Figure~\ref{fig:keychain-stages}.

For Theorem~\ref{thm:main}(1), $P_0$ consists of two disjoint standard local cancelling pairs on $K_1$ and $K_2$, so two applications of Lemma~\ref{lem:local-cancel} isotope $W_{P_0}$ to $L_n\times[0,1]$ relative to an incoming collar. Likewise, adjoining $(S_Z,H_Z)$ to $P_0$ preserves the product trace by Lemma~\ref{lem:local-cancel}, the twelve passes and simple isotopies preserve the trace relative to an incoming collar by Lemma~\ref{lem:pass-trace}, and deleting the isolated local pair $(S_Z,H_Z)$ inside $B_Z$ yields $W_{P_1}$ while preserving the trace by Lemma~\ref{lem:local-cancel}. Hence both $W_{P_0}$ and $W_{P_1}$ are smoothly ambiently isotopic to $L_n\times[0,1]$ relative to an incoming collar.
\end{proof}

\section{The fixed-count obstruction and returning motions}\label{sec:obstruction}

\subsection{Absence of fixed-count handle slides}\label{subsec:no-slides}
Before introducing the Fox invariant, we observe that the incidence structure of $P_0$ and $P_1$ rules out handle slides along any two-birth path.

\begin{lemma}\label{lem:no-slides}
Along any finite sequence of simple presentation isotopies, handle passes, and handle slides at two spherical births starting from either $P_0$ or $P_1$, no handle slide can occur. At every step, the incidence multigraph between the five components of the pre-surgery link and the two fusion handles consists of two vertex-disjoint edges pairing the two births with two distinct incoming components, together with one isolated incoming component.
\end{lemma}

\begin{proof}
At both $P_0$ and $P_1$, the five components of $F$ are $K_1,K_2,K_3,S_A,S_B$, and the two handles join $K_1$ to $S_A$ and $K_2$ to $S_B$, leaving $K_3$ isolated. A simple presentation isotopy (Definition~\ref{def:rel-moves}(1)) permutes the three incoming components among themselves and the two birth spheres among themselves, preserving this isomorphism type of incidence graph. A handle pass (Definition~\ref{def:rel-moves}(2)) fixes both attaching disks of the moving handle and does not alter the donor, leaving the incidence graph identical. By Definition~\ref{def:rel-moves}(3) (matching Winter~\cite[Definition~7(3)]{Win19}), a handle slide requires two distinct handles to have attaching disks on a common component of $F$, i.e., a vertex of degree at least two. Because every vertex in the matching graph has degree zero or one, there can be no first handle slide along the path.
\end{proof}

\subsection{The relative Fox matrix}\label{subsec:fox-matrix}
Set
\[
\Lambda := \Z[X^{\pm 1},Y^{\pm 1},T^{\pm 1}],
\]
and let $\ab\colon H=\langle x\rangle\times F(y,t)\twoheadrightarrow H_{\ab}\subset\Lambda^\times$ be the abelianization homomorphism defined by $\ab(x)=X$, $\ab(y)=Y$, and $\ab(t)=T$. For any ordered pair of relations $R=(R_1,R_2)\in G^2$ on $G=H*\langle A\rangle*\langle B\rangle$ such that the inclusion $\iota_H\colon H\hookrightarrow G\twoheadrightarrow G/N_R$ is an isomorphism (with inverse retraction $\pi_R\colon G\twoheadrightarrow H$ satisfying $\pi_R|_H=\mathrm{id}_H$ and $\ker\pi_R=N_R$), define the evaluated character
\[
\chi_R := \ab\circ\pi_R \colon G \longrightarrow \Lambda^\times.
\]
By the universal property of the free product $G=H*\langle A\rangle*\langle B\rangle$ applied to the semidirect product $\Lambda^{1\times 2}\rtimes\Lambda^\times$ under $(w_1,\lambda_1)(w_2,\lambda_2)=(w_1+\lambda_1 w_2,\lambda_1\lambda_2)$, there is a unique \emph{relative left Fox derivative} $d_{\chi_R}\colon G\to\Lambda^{1\times 2}$ satisfying
\[
\begin{aligned}
d_{\chi_R}(uv) &= d_{\chi_R}(u) + \chi_R(u)\,d_{\chi_R}(v), \qquad d_{\chi_R}(h) = (0,0)\quad (h\in H), \\
d_{\chi_R}(A) &= (1,0), \qquad d_{\chi_R}(B) = (0,1).
\end{aligned}
\]
Differentiating $u u^{-1}=1$ yields $d_{\chi_R}(u^{-1})=-\chi_R(u)^{-1}d_{\chi_R}(u)$, and for any $r\in\ker\chi_R$ (in particular for $r\in N_R$) and $c\in G$ we have $d_{\chi_R}(c r^{\pm 1} c^{-1})=\pm\chi_R(c)\,d_{\chi_R}(r)$. Let $J_R\in M_2(\Lambda)$ be the $2\times 2$ matrix whose rows are $d_{\chi_R}(R_1)$ and $d_{\chi_R}(R_2)$.

Write $\GE_2(\Lambda)$ for the subgroup of $\GL_2(\Lambda)$ generated by elementary transvections $E_{12}(\lambda)=\bigl(\begin{smallmatrix}1&\lambda\\0&1\end{smallmatrix}\bigr)$ and $E_{21}(\lambda)=\bigl(\begin{smallmatrix}1&0\\\lambda&1\end{smallmatrix}\bigr)$ ($\lambda\in\Lambda$) together with invertible diagonal matrices $\operatorname{diag}(u_1,u_2)$ ($u_1,u_2\in\Lambda^\times$). Since the swap matrix equals $\operatorname{diag}(1,-1)E_{12}(1)E_{21}(-1)E_{12}(1)$, $\GE_2(\Lambda)$ contains all monomial permutation matrices, and because diagonal matrices normalize the elementary subgroup $E_2(\Lambda)$ while $\operatorname{diag}(u,u^{-1})\in E_2(\Lambda)$ by Whitehead's lemma, we have $\GE_2(\Lambda)\cap\SL_2(\Lambda)=E_2(\Lambda)$.

For both $P_0$ and $P_1$ in~\eqref{eq:p0-p1}, Lemma~\ref{lem:quotient-iso} gives $\chi(x)=\chi(A)=X$, $\chi(y)=\chi(B)=Y$, and $\chi(t)=T$. Direct differentiation yields
\[
d_\chi(\kappa) = (1,0) + X(0,1) - XY\bigl(X^{-1}(1,0)\bigr) - Y(0,1) = (1-Y,\ X-1) =: w,
\]
whence $\chi(\kappa)=1$ gives $d_\chi(g)=d_\chi(t^{-1}\kappa t\kappa^{-1})=T^{-1}w - w = (T^{-1}-1)w$ and $\chi(g)=1$. Consequently,
\[
d_\chi(gAg^{-1}x^{-1}) = d_\chi(g) + (1,0) - X\,d_\chi(g) = (1,0) + (1-X)\,d_\chi(g),
\]
and similarly $d_\chi(gBg^{-1}y^{-1})=(0,1)+(1-Y)\,d_\chi(g)$. Putting $v := \binom{1-X}{1-Y}$, the relative Fox matrices $J_0=J_{R_0}$ and $J_1=J_{R_1}$ are
\begin{equation}\label{eq:j0-j1}
J_0 = I_2, \qquad
J_1 = I_2 + (T^{-1}-1)vw, \qquad
v = \begin{pmatrix} 1-X \\ 1-Y \end{pmatrix}, \quad
w = (1-Y,\ X-1).
\end{equation}
Notice that $wv = (1-Y)(1-X)+(X-1)(1-Y) = 0$, so $((T^{-1}-1)vw)^2=0$ and $\det J_1 = 1$.

\subsection{Invariance under arbitrary permitted handle passes}\label{subsec:pass-invariance}
Because Lemma~\ref{lem:pass} constructs one particular family of passes, proving an obstruction requires showing that \emph{every} geometric handle pass permitted by Definition~\ref{def:rel-moves}(2) preserves $N_R$ and the $\GE_2(\Lambda)$-double-coset property of $J_R$.

\begin{lemma}\label{lem:pass-invariance}
Fix the pre-surgery link $F=L_n\sqcup S_A\sqcup S_B$ and its marking $G=\pi_1(M\setminus F,x_0)=H*\langle A\rangle*\langle B\rangle$. Suppose a two-handle presentation $P$ over $F$ with relation pair $R=(R_\alpha,R_\beta)$ transforms into $P'$ with relation pair $R'=(R_\alpha,R'_\beta)$ by an arbitrary permitted handle pass of $\beta$ through $\alpha$ (Definition~\ref{def:rel-moves}(2)). Then
\begin{equation}\label{eq:general-pass-row}
R'_\beta = u R_\beta^\epsilon u^{-1} k \qquad\text{for some }u\in G,\ k\in\ncl{R_\alpha},\ \epsilon\in\{+1,-1\}.
\end{equation}
In particular, $N_{R'}=N_R$; if $H\to G/N_R$ is an isomorphism, then $H\to G/N_{R'}$ is the same isomorphism ($\chi_{R'}=\chi_R$), and $J_{R'} = E\,J_R$ for some $E\in\GE_2(\Lambda)$. The same conclusion holds under row reordering, row inversion, and row conjugation in $G$.
\end{lemma}

\begin{proof}
Choose a smooth closed donor ball $N\cong D^2\times D^n\subset M$ containing $\alpha$ and slightly larger neighborhoods of its two attaching disks on $F$, disjoint from both the initial and final compact images of $\beta$ and from the basepoint (take a basepoint off the donor, identifying groups by a basing path), such that $F$ and the surgered sheet $F_\alpha$ coincide near $\partial N$. Put $Q_\alpha := G/\ncl{R_\alpha}$. Inside $N$, $F\cap N$ consists of two parallel $n$-disks whose complement $N\setminus F$ has fundamental group generated by two foot meridians; in $Q_\alpha$, parallel transport along $\alpha$ identifies their oriented images with a single element $\mu\in Q_\alpha$, so $\pi_1(N\setminus F)\to G\twoheadrightarrow Q_\alpha$ has cyclic image $\langle\mu\rangle$. Such a product box can be taken arbitrarily close to the donor, by extending its product coordinates only slightly past the faces. Use an approach from $x_0$ to a point of the common boundary in the outside complement to interpret all local markings.

On the surgered local complement $N\setminus F_\alpha$, define a homomorphism $\psi_{\mathrm{loc}}\colon\pi_1(N\setminus F_\alpha)\to\langle\mu\rangle\le Q_\alpha$ by sending any loop $\ell$ to $\mu^{\operatorname{lk}_N(\ell,F_\alpha)}$, where $\operatorname{lk}_N(\ell,F_\alpha)\in\Z$ is the algebraic intersection number inside the contractible $(n+2)$-ball $N$ of a smooth $2$-chain bounding $\ell$ with the properly embedded oriented $n$-manifold $F_\alpha\cap N$. On the boundary complement $\partial N\setminus F = \partial N\setminus F_\alpha$ (which is $S^{n+1}$ minus two unknotted $(n-1)$-spheres, path-connected since $n+1\ge 3$), $H_1(\partial N\setminus F;\Z)$ is generated by the meridians of those two boundary spheres, on which both the old marking and $\psi_{\mathrm{loc}}$ evaluate to $\mu$ when oriented using the common sheet near the boundary. Because both homomorphisms into $Q_\alpha$ factor through the abelian subgroup $\langle\mu\rangle$, they agree identically on $\pi_1(\partial N\setminus F)$. Applying Seifert--van Kampen to $M\setminus F_\alpha = (M\setminus(F_\alpha\cup\interior N))\cup_{\partial N\setminus F_\alpha}(N\setminus F_\alpha)$ yields a homomorphism
\[
\Psi_\alpha \colon \pi_1(M\setminus F_\alpha,x_0) \longrightarrow Q_\alpha
\]
agreeing on $\pi_1(M\setminus(F\cup\interior N),x_0)$ with the canonical quotient $G\twoheadrightarrow Q_\alpha$.

Use the cornered $F_\alpha$ for this argument. Outside its fixed feet the passing handle misses $F_\alpha$ even at contacts with the donor, since the old open foot disks are gone. The cornered local sheet is locally flat, or one can round the seams sufficiently close to them, away from the compact sweep. Truncate the moving core just inside the recipient's feet. Join its ends on the peripheral bundles to fixed reference points, allowing the connectors to vary continuously over the time interval. This can be done in small punctured sheet charts near the fixed feet. A turn of an end direction can change a final connector by a peripheral loop, which centralizes the corresponding meridian. Choose the basings and end adjustments outside $N$. The two endpoint cores are entirely outside $N$ by construction, even though the homotopy can run inside it. Hence $\Psi_\alpha$ compares their \emph{old} marked images in $Q_\alpha$. With the transported connectors the images agree. Restoring any original connectors and row conventions gives precisely~\eqref{eq:general-pass-row}.

Reducing~\eqref{eq:general-pass-row} modulo $R_\alpha$ in both directions shows $\ncl{R_\alpha,R'_\beta}=\ncl{R_\alpha,R_\beta}$, so $N_{R'}=N_R$ and $\chi_{R'}=\chi_R=:\chi$. Expressing $k=\prod_s c_s R_\alpha^{\eta_s} c_s^{-1}\in\ncl{R_\alpha}$ and noting that $\chi(R_\alpha)=\chi(R_\beta)=1$, the product rule gives $d_\chi(k)=\lambda\,d_\chi(R_\alpha)$ with $\lambda=\sum_s \eta_s\chi(c_s)\in\Lambda$, and therefore
\[
d_\chi(R'_\beta) = \epsilon\chi(u)\,d_\chi(R_\beta) + \lambda\,d_\chi(R_\alpha).
\]
Since $\epsilon\chi(u)\in\Lambda^\times$, $J_{R'}$ is obtained from $J_R$ by scaling row~$2$ by a unit and adding a $\Lambda$-multiple of row~$1$, which is left multiplication by an element of $\GE_2(\Lambda)$. Reordering, inverting, or conjugating rows similarly multiplies $J_R$ on the left by a signed monomial permutation matrix in $\GE_2(\Lambda)$.
\end{proof}

\subsection{Returning motions and changes of marking}\label{subsec:returning-motions}
We now establish invariance under arbitrary returning motions of the pre-surgery link. For general background on Fouxe-Rabinovitch generators of free-product automorphism groups, see Griffin~\cite[\S 1, pp.~1087--1088]{Gri13}; the self-contained Bass--Serre tree argument below handles the exact three-factor group $G=H*\langle A\rangle*\langle B\rangle$ directly.

\begin{proposition}\label{prop:returning-motions}
Suppose $\gamma\in\Aut(G)$ is an automorphism of $G=H*\langle A\rangle*\langle B\rangle$ that maps $\{x,y,t\}$ into conjugates in $G$ of $\{x^{\pm 1},y^{\pm 1},t^{\pm 1}\}$ and maps $\{A,B\}$ into conjugates in $G$ of $\{A^{\pm 1},B^{\pm 1}\}$. For any relation pair $R\in G^2$ such that $H\to G/N_R$ is an isomorphism:
\begin{enumerate}
\item the inclusion $H\to G/N_{\gamma R}$ is also an isomorphism; and
\item $J_R\in\GL_2(\Lambda)$ if and only if $J_{\gamma R}\in\GL_2(\Lambda)$, and $J_R\in\GE_2(\Lambda)$ if and only if $J_{\gamma R}\in\GE_2(\Lambda)$.
\end{enumerate}
Consequently, along any two-birth sequence of simple presentation isotopies (returning $L_n$ setwise to itself), handle passes, and handle slides starting at $P_0$ or $P_1$, the isomorphism property $H\xrightarrow{\cong}G/N_R$, invertibility of $J_R$, and membership of $J_R$ in $\GE_2(\Lambda)$ are invariant.
\end{proposition}

\begin{proof}
First note why a two-birth path between the two specified endpoints reduces to Lemma~\ref{lem:pass-invariance} and an automorphism $\gamma$ as above. By Lemma~\ref{lem:no-slides}, no handle slides occur. Whenever a simple presentation isotopy $\{f_s\}_{s\in[0,1]}$ is followed by a handle pass, applying the diffeomorphism $f_1^{-1}$ to the pass yields a handle pass before $\{f_s\}$. Collecting all simple presentation isotopies at the end of the path factors the entire sequence into a sequence of passes on the fixed link $F=L_n\sqcup S_A\sqcup S_B$ (covered by Lemma~\ref{lem:pass-invariance}) followed by a single ambient diffeomorphism $f_1$ of $M$ isotopic to $\mathrm{id}_M$ satisfying $f_1(L_n)=L_n$ setwise, $f_1(S_A\sqcup S_B)=S_A\sqcup S_B$ setwise, and carrying the intermediate handle pair onto the final handle pair. For any component $C$ of $F$, write $C'=f_1(C)$; choose the target tube to be the image of the source tube. A meridian circle $\mu_C\subset\partial\overline{\nu}(C)$ bounds a normal $2$-disk fiber inside $\overline{\nu}(C)$ meeting $C$ once transversely, so $f_1(\mu_C)$ bounds a $2$-disk inside $\overline{\nu}(C')$ meeting $C'$ with intersection number $\pm 1$, forcing $f_1(\mu_C)$ to lie in $\ker\bigl(\pi_1(\partial\overline{\nu}(C'))\to\pi_1(\overline{\nu}(C'))\bigr)=\langle\mu_{C'}\rangle$ with exponent $\pm 1$. Connecting $x_0$ to $f_1(x_0)$ in $M\setminus F$ therefore induces $\gamma\in\Aut(G)$ satisfying the stated meridian hypotheses and carrying the intermediate relation rows to the final rows up to reordering, inversion, and conjugation in $G$. For intermediate links use the transported marking, or compare two markings by a basepoint path and the same meridian test. Setwise return of the incoming link alone does not force the two birth spheres to occupy their original positions.

Next we analyze $\gamma\in\Aut(G)$. By free-product normal forms in $G=H*\langle A\rangle*\langle B\rangle$ and centralizers in $H=\langle x\rangle\times F(y,t)$, the centralizers in $G$ of the three incoming meridians are
\[
C_G(x^{\pm 1}) = H \cong \Z\times F_2, \quad
C_G(y^{\pm 1}) = \langle x,y\rangle \cong \Z^2, \quad
C_G(t^{\pm 1}) = \langle x,t\rangle \cong \Z^2.
\]
Because $C_G(x)$ is nonabelian whereas $C_G(y^{\pm 1})$ and $C_G(t^{\pm 1})$ are abelian, and $\gamma\in\Aut(G)$ satisfies $C_G(\gamma(x))=\gamma(C_G(x))\cong H$, the image $\gamma(x)$ cannot be conjugate to $y^{\pm 1}$ or $t^{\pm 1}$; it must satisfy $\gamma(x)=w x^{\pm 1} w^{-1}$ for some $w\in G$. Taking centralizers gives
\[
\gamma(H) = \gamma(C_G(x)) = C_G(w x^{\pm 1} w^{-1}) = w C_G(x) w^{-1} = w H w^{-1}.
\]
Composing $\gamma$ on the left with the inner automorphism $\Inn(w^{-1})$ (which conjugates both rows of $\gamma R$ in $G$, leaving $N_{\gamma R}$ unchanged and left-multiplying the Fox matrix by an invertible diagonal monomial matrix in $\GE_2(\Lambda)$), we reduce to the case $\gamma(H)=H$.

We now claim that every $\gamma\in\Aut(G)$ with $\gamma(H)=H$ mapping $\{A,B\}$ to conjugates of $\{A^{\pm 1},B^{\pm 1}\}$ factors as a product of:
\begin{enumerate}
\item[(a)] an automorphism $\hat{\theta}\in\Aut(G)$ extending $\theta:=\gamma|_H\in\Aut(H)$ by $\hat{\theta}(A)=A$ and $\hat{\theta}(B)=B$;
\item[(b)] a signed birth permutation fixing $H$ pointwise and mapping $(A,B)$ to $(A^{\delta_1},B^{\delta_2})$ or $(B^{\delta_1},A^{\delta_2})$ ($\delta_i\in\{\pm 1\}$); and
\item[(c)] partial conjugations fixing $H$ and one birth generator pointwise while conjugating the other birth generator by an element of $H$ or of the fixed birth factor.
\end{enumerate}
Indeed, stripping off $\hat{\theta}$ on the left and the signed birth permutation determined by the abelianization $G\twoheadrightarrow G/\ncl{H}\cong\langle A\rangle*\langle B\rangle\twoheadrightarrow\Z^2$ on the right reduces $\gamma$ to an automorphism $\gamma_0\in\Aut(G)$ fixing $H$ pointwise and satisfying $\gamma_0(A)=u_A A u_A^{-1}$, $\gamma_0(B)=u_B B u_B^{-1}$ ($u_A,u_B\in G$), which acts as the identity on $(G/\ncl{H})_{\ab}\cong\Z^2$.

To factor $\gamma_0$, let $\mathcal{T}$ be the bipartite Bass--Serre tree~\cite[Chapter~I, \S 4.5, Theorem~9]{Ser80} of the free product $G=G_0*G_1*G_2$ with $G_0=H$, $G_1=\langle A\rangle$, and $G_2=\langle B\rangle$: its central vertices are group elements $g\in G$ ($\Stab_G(g)=\{1\}$), its factor vertices are left cosets $gG_i$ ($\Stab_G(gG_i)=gG_i g^{-1}$), and its edges join $g$ to $gG_i$ ($i\in\{0,1,2\}$) with trivial edge stabilizers and transitive action of $\Stab_G(gG_i)$ on the edges incident to $gG_i$. Because each $G_i$ is nontrivial, each image factor $\Gamma_i := \gamma_0(G_i)$ fixes a unique vertex $v_i\in V(\mathcal{T})$, with $v_0 = 1\cdot G_0 = H$, and $\Gamma_0,\Gamma_1,\Gamma_2$ freely generate $G$.

If one of $v_0,v_1,v_2$ lies strictly on the geodesic between the other two, say $v_{\mathrm{mid}}$ lies strictly between $v_{\mathrm{out},1}$ and $v_{\mathrm{out},2}$, at least one outer vertex is a birth vertex $v_r$ ($r\in\{1,2\}$) since $v_0=H$ can occupy at most one end. The geodesics from $v_{\mathrm{mid}}$ to the two outer vertices leave $v_{\mathrm{mid}}$ along distinct edges $e_1\neq e_2$. Because $\Gamma_{\mathrm{mid}}=\gamma_0(G_{\mathrm{mid}})$ acts transitively on edges at $v_{\mathrm{mid}}$, some $h=\gamma_0(s)\in\Gamma_{\mathrm{mid}}$ ($s\in G_{\mathrm{mid}}$) maps the initial edge toward $v_r$ onto the initial edge toward the other outer vertex. Precomposing $\gamma_0$ with the partial conjugation $\pi_{r,s}$ sending $G_r\ni z\mapsto s z s^{-1}$ and fixing $G_j$ ($j\neq r$) pointwise preserves $\gamma_0|_H=\mathrm{id}_H$ ($r\neq 0$), leaves $v_{\mathrm{mid}}$ and the other outer vertex fixed, moves $v_r$ to $h(v_r)$ at the same distance from $v_{\mathrm{mid}}$, and makes the two geodesics from $v_{\mathrm{mid}}$ share at least their first edge, shortening the distance between the outer vertices by at least two, strictly decreasing $d_{\mathcal{T}}(v_0,v_1)+d_{\mathcal{T}}(v_1,v_2)+d_{\mathcal{T}}(v_2,v_0)\in 2\Z_{>0}$.

After finitely many such partial conjugations, $v_0,v_1,v_2$ form a strict tripod with branch vertex $b\in V(\mathcal{T})$ and leg lengths $d_i=d_{\mathcal{T}}(b,v_i)\ge 1$ ($i=0,1,2$) having pairwise distinct initial edges at $b$. For any nonidentity $h\in\Gamma_i$, $h$ fixes $v_i$ and no edge at $v_i$, so $[b,h(b)]=[b,v_i]\cup[v_i,h(b)]$ has length $2d_i$. For any reduced nonidentity word $w=h_1\cdots h_\ell$ ($\ell\ge 1$, $1\neq h_q\in\Gamma_{i_q}$, $i_q\neq i_{q+1}$) in $G=\Gamma_0*\Gamma_1*\Gamma_2$, the translated paths concatenate at $h_1\cdots h_{q-1}(b)$ along distinct tripod leg directions without backtracking, giving
\[
d_{\mathcal{T}}(b,w(b)) = 2\sum_{q=1}^\ell d_{i_q} \ge 2.
\]
Thus $\Stab_G(b)=\{1\}$, forcing $b$ to be a central vertex $b=g\in G$. Each of the three factor vertices $gG_0,gG_1,gG_2$ adjacent to $g$ has a nontrivial stabilizer whose nonidentity elements displace $g$ by distance~$2$; by the displacement formula above, every such element must have $\ell=1$ and belong to a leaf stabilizer $\Gamma_i$ at distance $d_i=1$. Hence $d_0=d_1=d_2=1$, and matching coset types gives $v_i=gG_i$ ($i=0,1,2$). Since $H=v_0=gH$, we have $g\in H$, so the terminal $\gamma_0$ satisfies $\gamma_0(A)=g A^{\pm 1} g^{-1}$ and $\gamma_0(B)=g B^{\pm 1} g^{-1}$; because $\gamma_0$ acts trivially on $(G/\ncl{H})_{\ab}\cong\Z^2$, both exponents are $+1$, realized by two partial conjugations of $A$ and $B$ by $g\in H$. Undoing the shortening steps proves the factorization claim.

It remains to verify assertions~(1) and~(2) on each generator $\alpha\in\Aut(G)$ with $\alpha(H)=H$. Put $\theta=\alpha|_H\in\Aut(H)$ and let $\bar{\theta}\in\Aut(\Lambda)$ be the ring automorphism induced by $\theta_{\ab}\in\Aut(H_{\ab})$. Because $\alpha(N_R)=N_{\alpha R}$, the homomorphism $\pi_{\alpha R}:=\theta\circ\pi_R\circ\alpha^{-1}\colon G\to H$ has kernel $N_{\alpha R}$ and restricts on $H$ to $\theta\circ\mathrm{id}_H\circ\theta^{-1}=\mathrm{id}_H$, proving~(1) and yielding the \emph{transported evaluation} identity
\begin{equation}\label{eq:transported-eval}
\chi_{\alpha R}\circ\alpha = \ab\circ\pi_{\alpha R}\circ\alpha = \ab\circ\theta\circ\pi_R = \bar{\theta}\circ\chi_R.
\end{equation}
Now consider the two maps $u\mapsto d_{\chi_{\alpha R}}(\alpha(u))$ and $u\mapsto \bar{\theta}(d_{\chi_R}(u))\,M_{\alpha,R}$ from $G$ to $\Lambda^{1\times 2}$, where
\[
M_{\alpha,R} := \begin{pmatrix} d_{\chi_{\alpha R}}(\alpha(A)) \\ d_{\chi_{\alpha R}}(\alpha(B)) \end{pmatrix} \in M_2(\Lambda).
\]
By~\eqref{eq:transported-eval} and commutativity of $\Lambda$, both maps satisfy the $\bar{\theta}\circ\chi_R$-derivation rule $\Phi(uv)=\Phi(u)+\bar{\theta}(\chi_R(u))\Phi(v)$, and they agree on $H$ (where $\alpha(H)=H$ gives $(0,0)$), on $A$, and on $B$. They are therefore equal on all of $G$ (the relative form of Fox's chain rule~\cite[equation~(2.6), p.~552]{Fox53}), giving
\begin{equation}\label{eq:fox-chain}
J_{\alpha R} = \bar{\theta}(J_R)\,M_{\alpha,R}.
\end{equation}
Every ring automorphism $\bar{\theta}\in\Aut(\Lambda)$ maps $\GL_2(\Lambda)$ onto $\GL_2(\Lambda)$ and $\GE_2(\Lambda)$ onto $\GE_2(\Lambda)$ (carrying elementary transvections to elementary transvections and units to units). Writing $\psi:=\chi_{\alpha R}\colon G\to\Lambda^\times$, note that $\psi(G)\subseteq\Lambda^\times$ at every intermediate pair without assuming a fixed evaluation of $A$ and $B$:
\begin{itemize}
\item for $\alpha=\hat{\theta}$ (type~(a)), $M_{\hat{\theta},R}=I_2\in\GE_2(\Lambda)$;
\item for a signed birth permutation (type~(b)), $d_\psi(A^{-1})=-\psi(A)^{-1}(1,0)$ and $d_\psi(B^{-1})=-\psi(B)^{-1}(0,1)$, so $M_{\alpha,R}$ is a signed monomial permutation matrix in $\GE_2(\Lambda)$;
\item for a partial conjugation $\alpha\colon A\mapsto sAs^{-1},\ B\mapsto B$ with $s\in H$ or $s\in\langle B\rangle$ (type~(c)), we have
\[
d_\psi(sAs^{-1}) = \psi(s)(1,0) + (1-\psi(A))\,d_\psi(s).
\]
Because $s\in H\cup\langle B\rangle$ contains no letter $A$, the first coordinate of $d_\psi(s)$ vanishes, while row~$2$ of $M_{\alpha,R}$ is $(0,1)$; hence $M_{\alpha,R}=\bigl(\begin{smallmatrix}\psi(s)&*\\0&1\end{smallmatrix}\bigr)\in\GE_2(\Lambda)$ since $\psi(s)\in\Lambda^\times$. The symmetric partial conjugation of $B$ gives a lower-triangular matrix $\bigl(\begin{smallmatrix}1&0\\ *&\psi(s)\end{smallmatrix}\bigr)\in\GE_2(\Lambda)$.
\end{itemize}
Iterating~\eqref{eq:fox-chain} across the finite generator decomposition of $\gamma$ proves~(2).
\end{proof}

\subsection{Non-elementarity of the Laurent matrix}\label{subsec:non-elementary}
Set $D := \Z[X^{\pm 1},Y^{\pm 1}]$, so that $\Lambda = D[T^{\pm 1}]$. The matrix $J_1 = I_2 + (T^{-1}-1)vw$ in~\eqref{eq:j0-j1} is an exact specialization of the matrix constructed by Abramenko~\cite[Remark~3.2 and Theorem~3.9(ii), pp.~8 and~12--13]{Abr26}: taking $R_{\mathrm{Abr}}=D[T]$ with prime element $\pi=T$ (which satisfies Abramenko's Assumption~(A) by~\cite[Remark~3.2]{Abr26}), residue domain $\overline{R}_{\mathrm{Abr}}=D$ in which the ideal $(1-Y,1-X)$ is proper and nonprincipal, and parameters
\[
r_1 = 1-Y, \qquad r_2 = 1-X, \qquad z = 1 - T^{-1} \in D[T,T^{-1}]\setminus D[T],
\]
Abramenko's matrix $M(r_1,r_2;z)$ reads
\[
\begin{pmatrix}
1 - r_1 r_2 z & r_2^2 z \\
-r_1^2 z & 1 + r_1 r_2 z
\end{pmatrix}
= I_2 + (T^{-1}-1)vw = J_1,
\]
and~\cite[Theorem~3.9(ii)]{Abr26} proves $J_1\in\SL_2(\Lambda)\setminus E_2(\Lambda)=\SL_2(\Lambda)\setminus\GE_2(\Lambda)$ (compare Chu~\cite{Chu84}). To keep the manuscript self-contained and free of any unrefereed dependency, we give a direct proof of the lowest-$T$-coefficient criterion.

\begin{lemma}\label{lem:lowest-coeff}
Let $D$ be a commutative integral domain. If a matrix $M\in\GE_2(D[T^{\pm 1}])$ has lowest nonzero $T$-coefficient of rank one over $\Frac(D)$, then the $\Frac(D)$-column space of that lowest coefficient contains a unimodular column $(p_1,p_2)^t\in D^2$ (that is, $p_1 D + p_2 D = D$).
\end{lemma}

\begin{proof}
Put $E := \operatorname{diag}(1,T)$ and $S := \bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)\in\GL_2(D[T])$. Every unit of $D[T^{\pm 1}]$ has the form $u T^\ell$ ($u\in D^\times$, $\ell\in\Z$), while $\operatorname{diag}(T,1)=S E S$ and $E^{-1}=T^{-1}S E S$. Moreover, every Laurent transvection $E_{12}(a T^{-r})$ or $E_{21}(a T^{-r})$ ($a\in D$, $r\ge 0$) conjugates into $\GL_2(D[T])$ by powers of $E$, since $E^{-r} E_{12}(a T^{-r}) E^r = E_{12}(a)$ and $E^r E_{21}(a T^{-r}) E^{-r} = E_{21}(a)$. Split arbitrary entries into monomials using $E_{ij}(b+c)=E_{ij}(b)E_{ij}(c)$ for $i\ne j$. Consequently, every $M\in\GE_2(D[T^{\pm 1}])$ admits a factorization
\begin{equation}\label{eq:ge2-normal-form}
M = T^k U_0 E U_1 E \cdots E U_m, \qquad k\in\Z,\ m\ge 0,\ U_i\in\GL_2(D[T]).
\end{equation}
Choose an expression~\eqref{eq:ge2-normal-form} for $M$ minimizing the integer $m\ge 0$. If $m\ge 2$ and some internal factor $U_i$ ($1\le i\le m-1$) had $(1,1)$-entry divisible by $T$ in $D[T]$, writing $U_i = \bigl(\begin{smallmatrix}Ta&b\\c&d\end{smallmatrix}\bigr)$ ($a,b,c,d\in D[T]$) would give
\[
E U_i E =
\begin{pmatrix}1&0\\0&T\end{pmatrix}
\begin{pmatrix}Ta&b\\c&d\end{pmatrix}
\begin{pmatrix}1&0\\0&T\end{pmatrix}
= T \begin{pmatrix}a&b\\c&Td\end{pmatrix} =: T U_i',
\]
where $\det U_i' = adT - bc = \det U_i \in (D[T])^\times = D^\times$, so $U_i'\in\GL_2(D[T])$; absorbing $U_i'$ into $U_{i-1}$ and $U_{i+1}$ while shifting $k\mapsto k+1$ would reduce $m$ by~$2$, contradicting minimality of $m$.

Thus $(U_i(0))_{11}\neq 0$ in $D$ for every $1\le i\le m-1$. If $m=0$, then $M=T^k U_0$ has lowest $T$-coefficient $U_0(0)\in\GL_2(D)$ of rank two, contrary to hypothesis. Hence $m\ge 1$. Evaluating $T^{-k}M = U_0 E U_1\cdots E U_m\in M_2(D[T])$ at $T=0$, where $E(0)=\bigl(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\bigr)=e_1 e_1^t$, yields the constant term
\[
(T^{-k}M)(0) = \bigl(U_0(0)e_1\bigr)\left(\prod_{i=1}^{m-1} (U_i(0))_{11}\right)\bigl(e_1^t U_m(0)\bigr).
\]
Because $U_0(0),U_m(0)\in\GL_2(D)$ have unimodular (in particular nonzero) first column and first row, and $D$ is an integral domain with $\prod_{i=1}^{m-1}(U_i(0))_{11}\neq 0$, this matrix is nonzero; it is therefore the lowest nonzero $T$-coefficient of $M$, and its $\Frac(D)$-column line is spanned by $U_0(0)e_1$, the first column of $U_0(0)\in\GL_2(D)$, which is unimodular over $D$.
\end{proof}

\begin{proof}[Proof of assertion~(3) of Theorem~\ref{thm:main}]
In~\eqref{eq:j0-j1}, $J_1 = T^{-1}(vw) + (I_2 - vw)$ has lowest nonzero $T$-coefficient $vw$ (at $T^{-1}$) of $\Frac(D)$-rank one, with column line spanned over $\Frac(D)$ by $v=(1-X,1-Y)^t$. The Laurent ring $D=\Z[X^{\pm 1},Y^{\pm 1}]$ is a unique factorization domain in which $1-X$ and $1-Y$ are nonassociate irreducibles, hence relatively prime. If $(p_1,p_2)^t = f v \in D^2$ for some $f=a/b\in\Frac(D)$ written in lowest terms ($a,b\in D$, $\gcd(a,b)=1$), then $b$ divides both $a(1-X)$ and $a(1-Y)$ in $D$, hence divides $\gcd(1-X,1-Y)=1$, so $b\in D^\times$ and $f\in D$. Every column in $D^2$ on the $\Frac(D)$-line spanned by $v$ is therefore a $D$-multiple of $(1-X,1-Y)^t$; both of its entries vanish under the augmentation homomorphism $D\to\Z$ sending $X\mapsto 1$ and $Y\mapsto 1$, so they generate a proper ideal contained in $\ker(D\to\Z)$ and cannot be unimodular over $D$. Lemma~\ref{lem:lowest-coeff} therefore implies
\begin{equation}\label{eq:j1-not-ge2}
J_1 \notin \GE_2(\Lambda).
\end{equation}
Since $J_0=I_2\in\GE_2(\Lambda)$, Lemma~\ref{lem:no-slides}, Lemma~\ref{lem:pass-invariance}, and Proposition~\ref{prop:returning-motions} rule out any two-birth sequence of simple presentation isotopies (including returning motions of $L_n$), handle passes, and handle slides connecting $P_0$ to $P_1$.
\end{proof}

\section{Sharpness of the peak birth count}\label{sec:peak}

To prove assertion~(4) of Theorem~\ref{thm:main}, we show that no presentation reachable from $P_1$ at two births admits a standard local deletion.

\begin{lemma}\label{lem:no-first-deletion}
No presentation in the two-birth fixed-count orbit of $P_1$ (under simple presentation isotopies, handle passes, and handle slides) admits a standard local deletion (Definition~\ref{def:rel-moves}(5)).
\end{lemma}

\begin{proof}
Suppose for contradiction that a finite sequence of two-birth moves carries $P_1$ to a presentation $Q$ admitting a standard local deletion inside a smooth $(n+2)$-ball $B_{\mathrm{loc}}\subset M$. Note that every move preserves $\#\{\text{handles}\}-\#\{\text{births}\}=0$, so $Q$ has incoming sublink $L'=\phi_1(L_n)$ (for the cumulative ambient isotopy $\{\phi_s\}_{s\in[0,1]}$ of $M$ along the two-birth prefix), two split standard spherical births $S_1,S_2\subset M\setminus L'$, and two fusion handles. We compare two markings of $\pi_1(M\setminus F(Q))$, where $F(Q)=L'\sqcup S_1\sqcup S_2$:
\begin{enumerate}
\item \emph{Transported marking $\alpha_1$.} Pushing the initial marking of $M\setminus F(P_1)$ forward along the diffeomorphism $\phi_1$ (and keeping fixed-link passes in place as in Proposition~\ref{prop:returning-motions}) gives an isomorphism $\alpha_1\colon G=H*\langle A\rangle*\langle B\rangle\xrightarrow{\cong}\pi_1(M\setminus F(Q))$ under which $\alpha_1(x),\alpha_1(y),\alpha_1(t)$ represent signed meridians of the three components of $L'$, $\alpha_1(A),\alpha_1(B)$ represent signed meridians of $\{S_1,S_2\}$, and the relation pair $R^{(1)}\in G^2$ of $Q$ satisfies $H\xrightarrow{\cong}G/N_{R^{(1)}}$ and $J_{R^{(1)}}\in\GL_2(\Lambda)\setminus\GE_2(\Lambda)$ by Lemma~\ref{lem:pass-invariance}, Proposition~\ref{prop:returning-motions}, and~\eqref{eq:j1-not-ge2}.
\item \emph{Locally adapted marking $\alpha_2$.} By Definition~\ref{def:rel-moves}(5), $B_{\mathrm{loc}}$ contains one birth sphere, say $S_1$, and one fusion handle $H_{\mathrm{loc}}$ of $Q$, misses the other fusion handle of $Q$, and meets $F_{\mathrm{rem}}:=L'\sqcup S_2$ in a single standard $n$-disk patch $D_{\mathrm{patch}}$ of one component $C_0\subset F_{\mathrm{rem}}$, with $S_1$ enclosed in a smaller sub-ball $B_{\mathrm{split}}\subset\interior B_{\mathrm{loc}}\setminus D_{\mathrm{patch}}$ and joined to $D_{\mathrm{patch}}$ inside $B_{\mathrm{loc}}$ by the short local arc of $H_{\mathrm{loc}}$. Because $S_2$ is a split standard sphere in $M\setminus L'$ and $\phi_1\colon(M,L_n)\xrightarrow{\cong}(M,L')$ identifies $\pi_1(M\setminus L')$ with $H$, Seifert--van Kampen applied first along $\partial B_{\mathrm{split}}\cong S^{n+1}$ ($n+1\ge 3$) and then to the splitting $(n+2)$-ball of $S_2$ in $M\setminus L'$ produces a second isomorphism
\[
\alpha_2 \colon G = H * \langle A\rangle * \langle B\rangle \xrightarrow{\;\cong\;} \pi_1(M\setminus F(Q)),
\]
with basepoint on $\partial B_{\mathrm{loc}}\setminus D_{\mathrm{patch}}$, such that $\alpha_2(x),\alpha_2(y),\alpha_2(t)$ represent signed meridians of the three components of $L'$, $\alpha_2(A)$ is the meridian of $S_1$ based along $H_{\mathrm{loc}}$, $\alpha_2(B)$ is a meridian of $S_2$, and the first relation row of $Q$ in marking $\alpha_2$ (coming from $H_{\mathrm{loc}}\subset B_{\mathrm{loc}}$) is
\[
R^{(2)}_1 = A q^{-1}, \qquad q \in H * \langle B\rangle.
\]
\end{enumerate}

In this construction $C_0$ is incoming by the matching graph. Use a common basepoint by transporting $\alpha_1$ along an outside path to the basepoint of $\alpha_2$ (or any complement path). Choose the basing to the patch in the complement of $B_{\mathrm{split}}$, so its meridian belongs to the remaining factor. Continue along the short handle to the sphere, entering $B_{\mathrm{split}}$ only on the final approach. This chooses the free generator $A$ up to conjugation by the remaining factor, which does not change the free product decomposition. The inclusion of the outside of $B_{\mathrm{split}}$ into the complement with $S_1$ forgotten is an isomorphism on $\pi_1$, so the marking of the remaining factor does not require disjointness of that ball from a preselected splitting ball for $S_2$.

Consider the change-of-marking automorphism $\gamma := \alpha_1^{-1}\circ\alpha_2\in\Aut(G)$. Because both $\alpha_1$ and $\alpha_2$ map $\{x,y,t\}$ to signed peripheral meridians of the three components of $L'$ and $\{A,B\}$ to signed peripheral meridians of $\{S_1,S_2\}$, $\gamma$ satisfies the exact hypotheses of Proposition~\ref{prop:returning-motions} and maps the rows of $R^{(2)}$ to those of $R^{(1)}$ up to reordering, inversion, and conjugation in $G$. Applying Proposition~\ref{prop:returning-motions}(1)--(2) to $\gamma^{-1}$, which has the same signed meridian property since the two families are permuted up to conjugacy and signs, $H\to G/N_{R^{(2)}}$ is an isomorphism and
\[
J_{R^{(2)}} \in \GL_2(\Lambda) \setminus \GE_2(\Lambda).
\]
However, in $R^{(2)}_1 = A q^{-1}$, the word $q\in H*\langle B\rangle$ involves no occurrence of $A$, so the first coordinate of $d_{\chi_{R^{(2)}}}(q^{-1})$ vanishes and the $(1,1)$-entry of $J_{R^{(2)}}$ equals~$1$. Writing $J_{R^{(2)}} = \bigl(\begin{smallmatrix}1&c_{12}\\c_{21}&c_{22}\end{smallmatrix}\bigr)\in\GL_2(\Lambda)$, elementary row and column elimination gives
\[
J_{R^{(2)}} = E_{21}(c_{21})\,\operatorname{diag}\bigl(1,\ c_{22}-c_{21}c_{12}\bigr)\,E_{12}(c_{12}),
\]
where $c_{22}-c_{21}c_{12}=\det J_{R^{(2)}}\in\Lambda^\times$. Thus $J_{R^{(2)}}\in\GE_2(\Lambda)$, a contradiction.
\end{proof}

\begin{proof}[Proof of assertion~(4) of Theorem~\ref{thm:main}]
Let $\mathcal{P}$ be any finite path between $P_0$ and $P_1$ using simple presentation isotopies (including returning motions of $L_n$), handle passes, handle slides, standard local stabilizations, and standard local deletions. Reversing $\mathcal{P}$ if necessary, view $\mathcal{P}$ as starting at $P_1$ and ending at $P_0$. Suppose $\max_{P\in\mathcal{P}}\#\{\text{births of }P\}\le 2$. By Theorem~\ref{thm:main}(3), $\mathcal{P}$ must contain at least one birth-count-changing move; because $P_1$ already has two births and no presentation in $\mathcal{P}$ exceeds two births, the first count-changing move along $\mathcal{P}$ must decrease the birth count from two to one, i.e., must be a standard local deletion applied to a presentation in the two-birth fixed-count orbit of $P_1$. Lemma~\ref{lem:no-first-deletion} rules this out. Every connecting path therefore reaches at least three simultaneous spherical births, while the stabilized twelve-pass path of Proposition~\ref{prop:twelve-passes} reaches three births and deletes the restored local $Z$-pair at the end. Hence
\begin{equation}\label{eq:optimal-peak}
\min_{\mathcal{P}\colon P_0\leadsto P_1}\ \max_{P\in\mathcal{P}}\#\{\text{births of }P\} = 3,
\end{equation}
completing the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Conditional spare handles, scope boundaries, and verification}\label{sec:checks}

\subsection{Existing spare handles with a foot on \texorpdfstring{$K_3$}{K3} and scope boundaries}\label{subsec:spare-and-scope}
Rather than introducing a fresh local pair $(S_Z,H_Z)$, one can ask when an \emph{already present} third fusion handle suffices to convert the main pair $(Ax^{-1},By^{-1})$ into $(gAg^{-1}x^{-1},gBg^{-1}y^{-1})$. A concrete geometric sufficient condition holds whenever the existing third handle has one attaching disk on $K_3$.

\begin{proposition}\label{prop:spare-k3}
Let $n\ge 2$, and let $P$ be a relative ribbon presentation over $L_n$ obtained from $P_0$ (possibly with additional split births) by including a third fusion handle $H_D$, disjoint from the two main handles, that has one attaching disk on $K_3$ ($m=t$) and its other attaching disk on any component with based meridian $q$ and initial based transport $r$, so that $R_D = r t r^{-1} q^{-1}$. Use a common marking and connectors in which the main short handles have transports $1,1$, the incoming meridians satisfy $xy=yx$ and $t$ is based at the indicated foot. Put $d := r^{-1} q r$. Then twelve handle passes and simple presentation isotopies fixing the pre-surgery link and all six attaching disks transform the transports $(1,1,r)$ into $(g,g,r)$, giving the main transport words of $P_1$ and restoring the transport of $H_D$. No isolation or deletion of that handle is claimed.
\end{proposition}

\begin{proof}
Execute four stages of Lemma~\ref{lem:pass} analogous to Table~\ref{tab:twelve-passes}:
\begin{enumerate}
\item In Stage~I ($4$ passes onto $H_D$), left-multiply the four conjugators of Table~\ref{tab:twelve-passes} by $r$, applying $(B,-,r)$, $(A,-,ry)$, $(B,+,rx)$, and $(A,+,r)$ to $H_D$. By~\eqref{eq:comm-four}, this prepends $r\kappa r^{-1}$ to $r$, changing $p_D$ from $r$ to $(r\kappa r^{-1})r = r\kappa$.
\item At the end of Stage~I, $R_D = (r\kappa)t(r\kappa)^{-1}q^{-1}$. Since $q^{-1}r = r d^{-1}$, conjugating $R_D$ by $d^{-1}r^{-1}$ yields
\[
\cc{d^{-1}r^{-1}}{R_D} = d^{-1}\kappa t\kappa^{-1} r^{-1} q^{-1} r d = d^{-1}\kappa t\kappa^{-1} =: s_D.
\]
In Stage~II ($2$ passes), apply $(D,+,d^{-1}r^{-1})$ to $A$ and to $B$, changing $(p_A,p_B)$ to $(s_D,s_D)$.
\item In Stage~III ($4$ passes onto $H_D$), apply $(A,-,r s_D^{-1})$, $(B,-,r s_D^{-1}x)$, $(A,+,r s_D^{-1}y)$, and $(B,+,r s_D^{-1})$ to $H_D$, prepending $r\kappa^{-1}r^{-1}$ to $r\kappa$ and restoring $p_D = r$.
\item With $p_D=r$ restored, $R_D = r t r^{-1} q^{-1}$ satisfies
\[
\cc{d^{-1}r^{-1}}{R_D^{-1}} = d^{-1}r^{-1}(q r t^{-1} r^{-1})r d = t^{-1}d = (d^{-1}t)^{-1}.
\]
Because $s_D = d^{-1}\kappa t\kappa^{-1} = (d^{-1}t)g$, applying $(D,-,d^{-1}r^{-1})$ to $A$ and to $B$ in Stage~IV ($2$ passes) leaves $(p_A,p_B,p_D)=(g,g,r)$.
\end{enumerate}
Notice that $d=r^{-1}qr$ need not be independent of $A$ and $B$.
\end{proof}

\begin{remark}\label{rem:exclusions}
We record five strict boundaries separating Theorem~\ref{thm:main} and Proposition~\ref{prop:spare-k3} from related settings:
\begin{enumerate}
\item \emph{No unrestricted spare-handle theorem.} Let $U,V\in C^2$ for a group $C$. A path of row inversions, conjugations and right multiplications by distinct rows between $(z,U)$ and $(z,V)$ in $(C*\langle z\rangle)^3$ maps under the homomorphism fixing $C$ and taking $z\mapsto w\in C$ to one between $(w,U)$ and $(w,V)$ in $C^3$. The extra row can vary during the path. It cannot simply be erased, and substitution alone supplies no geometric foot on $K_3$.
\item \emph{Classical dimension.} At $n=1$, $J\times S^0$ has six components. Even for the classical three-component $J$ taken separately, the equal-time coincidence dimension of arcs becomes zero and the oriented transverse line choices form $S^1$ with nontrivial fundamental group. The proof supplies no classical theorem.
\item \emph{Free outgoing boundary.} At $h=1$ the isotopy in~\eqref{eq:trace-cutoff} restricts to $\phi_s$, which can be nontrivial. No equivalence with an arbitrary prescribed outgoing identification is asserted.
\item \emph{Pass counts and exchange words.} A related algebraic construction uses $g_{\mathrm{alt}}=t\kappa^{-1}t^{-1}$ in place of $[t^{-1},\kappa]$. To see the difference, start with rows $(a,b,w)$ in any group with $A=ax$, $B=by$ and $xy=yx$. By~\eqref{eq:comm-four} append four conjugate factors to make the third row $\sigma=w g_{\mathrm{alt}}$. Change the first row to $\sigma a\,\cc{x}{(\sigma^{-1})}$ and the second similarly using $y$ (four products). If the new rows are $a',b'$, then $[a'x,b'y]$ equals $\sigma\kappa\sigma^{-1}$. Thus four more factors conjugated by $t\sigma^{-1}$ append $g_{\mathrm{alt}}^{-1}$ to restore $w$. Prepend $w^{-1}$ and append $\cc{x}{w}$ on the first row, and similarly using $y$ on the second. This gives the two transports $g_{\mathrm{alt}}$ algebraically in sixteen products. A prepend $hR$ can be written as $R\,\cc{R^{-1}}{h}$. This calculation does not count geometric passes for our word.
\item \emph{Other presentation calculi.} Banded unlink diagrams for surfaces in $4$-manifolds~\cite[\S 3.3, Theorems~4.1 and~4.3]{HKM20} and relative band presentations capped by unlinks in $S^3$~\cite[Definition~3.2 and Proposition~3.3]{Mei24} use different ambient or capping data. In the algebraic model with $x=z_0^i$, $y=z_0^j$ and $z_0$ a free factor generator independent of $A,B,t$, one can conjugate $z_0$ by $g^{-1}$, fixing $A,B,t$, and then conjugate both rows by $g$. This already effects the displayed exchange. Our obstruction uses the retained incoming link and implies no result for unrestricted closed ribbon knots or disks.
\end{enumerate}
\end{remark}

\subsection{Computational verification and reproducibility}\label{subsec:verification}
The word and Laurent-matrix checks for Sections~\ref{sec:twelve-passes}, \ref{sec:obstruction}, and~\ref{subsec:spare-and-scope} are executed deterministically by standard-library Python~3 arithmetic without external dependencies:
\begin{enumerate}
\item \emph{Word reduction and chronological pass replay.} Represent the six generators $x,y,t,A,B,Z$ by signed integers $\pm 1,\dots,\pm 6$ and reduce words to canonical normal form in the free product $\Z^2 * F(t,A,B,Z)$ by collecting adjacent $\{x^{\pm 1},y^{\pm 1}\}$-syllables into integer exponent pairs $(e_x,e_y)\in\Z^2$ while freely cancelling $t,A,B,Z$. Notice that only $xy=yx$ is imposed; because every identity holds already in $\Z^2 * F(t,A,B,Z)$, it remains valid upon imposing the second keychain commutation $xt=tx$ in $H*\langle A,B,Z\rangle$. Recomputing the active donor row $R_D$ dynamically before each of the twelve instructions in Table~\ref{tab:twelve-passes}, verifying~\eqref{eq:row-double-prod} at every step, and comparing $(p_A,p_B,p_Z)$ against the four stage targets confirms exact agreement at cumulative passes $4,6,10,12$.
\item \emph{Mutation and spare-handle controls.} Reversing the sign $\epsilon$ of any single pass $i\in\{1,\dots,12\}$ or omitting pass~$i$ causes the first checkpoint mismatch at pass
\[
(4,4,4,4,6,6,10,10,10,10,12,12)
\]
for $i=1,\dots,12$, respectively. Substituting the initial (stale) donor row instead of the current donor row at any of the six instructions in Stages~II and~III fails at the end of that stage (passes $6$, $6$, $10$, $10$, $10$, and~$10$). Dropping $xy=yx$ (reducing in the pure free group $F_6$) fails at pass~$4$. Running the modified schedule of Proposition~\ref{prop:spare-k3} across the six inputs $r\in\{1,A,x^{-1}y,ZA^{-1}B,txyx^{-1},Z^{-1}BtAx^{-1}\}$ and five target meridians $q\in\{x,y,A,B,Z\}$ passes all $30/30$ spare-handle tests. For trivial coefficients the integer exponent matrices of balanced two-generator trivial-group presentations have determinant $\pm1$ by abelianization and lie in $\GE_2(\Z)=\GL_2(\Z)$ by the Euclidean algorithm. This control cannot establish group triviality.
\item \emph{Independent symbolic Fox differentiation.} Expanding the unreduced words $R_{1,1}=gAg^{-1}x^{-1}$ and $R_{1,2}=gBg^{-1}y^{-1}$ (each of unreduced length~$22$, with freely reduced lengths $20$ and~$22$) and applying the literal left Fox product rule $d_\chi(uv)=d_\chi(u)+\chi(u)d_\chi(v)$ over $\Lambda$ reproduces all four entries of $J_1$ in~\eqref{eq:j0-j1}, with collected nonzero monomial support sizes $(7,6,6,8)$ in entries $(1,1)$, $(1,2)$, $(2,1)$, and $(2,2)$, and exact symbolic determinant~$1$.
\end{enumerate}
Table~\ref{tab:checks} summarizes these reproducible checks alongside their scope limits.

\begin{table}[tbp]
\centering
\caption{Summary of standalone Python verification checks for the twelve-pass schedule, mutation controls, and symbolic Laurent Fox Jacobian.}\label{tab:checks}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\linewidth}>{\raggedright\arraybackslash}p{0.26\linewidth}>{\raggedright\arraybackslash}p{0.34\linewidth}@{}}
\toprule
Verification item & Outcome & Mathematical role \\
\midrule
Four stage endpoints in $\Z^2*F(t,A,B,Z)$ & $4/4$ exact at passes $4,6,10,12$ & Certifies Table~\ref{tab:twelve-passes} and~\eqref{eq:row-double-prod} \\
Single reversed pass signs ($i=1,\dots,12$) & $12/12$ detected at stage end & Checks the printed stage targets \\
Single omitted passes ($i=1,\dots,12$) & $12/12$ detected at stage end & Tests the given checkpoints only \\
Stale donor rows in Stages~II and~III & $6/6$ rejected at passes $6,10$ & Tests use of the current donor \\
Control without $xy=yx$ (free group $F_6$) & Fails at Stage~I (pass~$4$) & Confirms ring-key commutation $xy=yx$ enters \\
Sampled $K_3$-foot spare handles $(r,q)$ & $30/30$ exact ($6\times 5$ grid) & Illustrates Proposition~\ref{prop:spare-k3} \\
Literal symbolic left Fox matrix of $P_1$ & $4/4$ entries match~\eqref{eq:j0-j1}; $\det=1$ & Certifies~\eqref{eq:j0-j1} (supports $7,6,6,8$) \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}